\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Concentration of the Number of Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation Range},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.2}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/concentration-number-nash-equilibria-gaussian-games}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\allowdisplaybreaks[2]
\title{Concentration of the Number of Nash Equilibria\\ in Gaussian Bimatrix Games\\ Across the Full Correlation Range}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}\lefthyphenmin=2 \righthyphenmin=3
We count all pure and mixed Nash equilibria in an $n\times n$ game
with independent standard Gaussian payoff pairs of within-cell
correlation $r$. Let $N_n(r)$ be this count and $a_n(r)$ the
expectation of $n^{-1}\log N_n(r)$. We prove that for every
deterministic sequence $r_n\in[-1,1]$,
\[
 \frac{\log N_n(r_n)}{n}-a_n(r_n)\longrightarrow0
 \quad\text{almost surely and in every finite }L^p .
\]
The result includes identical payoffs and zero sum in every
dimension. At each fixed positive deviation the upper tail decays
exponentially in $n$ and the lower tail admits a stretched
exponential bound, uniformly in $r$. The functions $a_n$ are
equicontinuous up to both endpoints. For games coupled by the same
two Gaussian matrices we also control upward deviations
simultaneously at every regular correlation; we give no
simultaneous lower bound. We do not prove that the means $a_n(r)$
converge.
The proof replaces a single Gaussian projection. Only a small
fraction of equilibria need survive the replacement. Counting
the survivors in reverse cancels the cost of selecting them.
To compare nearby correlations, a separate perturbation moves both
strategies within their supports: each equilibrium support pair of
linear size remains an equilibrium with conditional probability at
least $e^{-Cn\epsilon}$,
where $\epsilon$ tends to zero with the size of the perturbation.
These arguments
reduce existence of a continuous limiting rate on the closed
interval to convergence of the means on a dense subset of its
interior. The text belongs to a series with our texts ``The Typical
Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.5,
doi:10.5281/zenodo.25341317), ``Finite-Variance Universality for
the Typical Number of Nash Equilibria'' (version 1.3,
doi:10.5281/zenodo.25362771), ``Payoff Correlation and the
Typical Number of Nash Equilibria'' (version 1.4,
doi:10.5281/zenodo.25363143), ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation $-9/20$''
(version 1.1, doi:10.5281/zenodo.25370097) and ``The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games''
(version 1.0, doi:10.5281/zenodo.25400153).
The fourth of these proves with computer assistance that the means
$a_n(r)$ converge at $r=-9/20$, to a constant in
$(0.1981269210,0.1981269238)$, and on an open interval about $-9/20$
of unspecified length. The payoff-correlation text identifies the limit
near zero sum and, using computer-assisted results of the Gaussian
text, near independence; at other fixed correlations convergence of
the means remains open. The fifth proves conditions that any failure
of convergence of the means $a_n(r)$ must satisfy; it does not prove
convergence, so whether the limit exists at every correlation remains
open. The paper has not yet been peer
reviewed.
\end{abstract}


\section{The equilibrium count in a typical game}\label{main:sec}
Games with unusually many equilibria can dominate the expected
count. In that case the mean gives a poor guide to what an observer
sees in one realization. A more stable
quantity is the logarithm of the count per action. How much does
it fluctuate from one game to another when the two players'
payoffs can become arbitrarily strongly correlated?

\subsection{Model and main statements}

Let $X,Y$ be independent $n$ by $n$ matrices of independent standard
normal entries. With $-1\le r\le1$ the row and column payoff matrices
are
\[
 A=X,\qquad B=B(r)=rX+\sqrt{1-r^2}\,Y .
\]
A pair of probability vectors $p,q$ is an equilibrium if the
support of $p$ lies among maximizers of $Aq$ and the support of
$q$ among maximizers of $B^\top p$. At each deterministic $r$,
almost surely the support sizes agree, all unused inequalities are
strict, and each pair of supports admits at most one equilibrium.
Indeed, a larger set of replies against a smaller support would
give a rectangular Gaussian contrast system with a nonzero kernel.
On equal sizes the two square contrast matrices are invertible
almost surely. Unused scores have continuous conditional laws.
This uses only marginal rank and independence across cells and
includes $r=\pm1$. A support pair will be called a label.
By existence \cite{nash} and enumeration, the exact count satisfies
\[
 1\le N_n(r)\le\binom{2n}n\le4^n,\qquad
 L_n(r)=n^{-1}\log N_n(r),\qquad a_n(r)=\mathbb E L_n(r).
\]

We use natural logarithms. When $r=-1$, the set of equilibria
is the product of two convex optimal-strategy sets. Almost sure
finiteness then gives $N_n(-1)=1$. At $r=1$ the two matrices
coincide. Conditioning on one player's matrix leaves no randomness
in the other's. The results below cover these singular laws as well
as sequences approaching them at arbitrary speeds.

\begin{theorem}[Concentration on the closed interval]\label{main:conc}
For every $h>0$ there are positive constants $c,C,\nu$ depending
only on $h$ such that for all $n\ge1$,
\begin{align*}
 \sup_{-1\le r\le1}\Pr\{L_n(r)-a_n(r)>h\}&\le C e^{-cn},\\
 \sup_{-1\le r\le1}\Pr\{a_n(r)-L_n(r)>h\}&\le C e^{-c n^\nu}.
\end{align*}
For each deterministic sequence $r_n\in[-1,1]$, under any coupling
across dimensions, $L_n(r_n)-a_n(r_n)\to0$ almost surely and in
every finite $L^p$. If $\liminf_n a_n(r_n)>0$, then for each
$1\le p<\infty$,
\[
 \|L_n(r_n)-a_n(r_n)\|_p=O(n^{-1/2}),
\]
where the constant may also depend on a positive lower bound for
the means. In particular the variance is then $O(1/n)$.
\end{theorem}
\begin{proof}
Fix $h>0$ and $0<\gamma<h/4$, and write $F=\log(e^{\gamma n}+N_n(r))$.
Since $N_n(r)\ge1$, we have $0\le F/n-L_n(r)\le\gamma+n^{-1}\log2$,
hence also $0\le\mathbb EF/n-a_n(r)\le\gamma+n^{-1}\log2$.
Theorem~\ref{ep6:exp} gives the first tail estimate. For
$n\ge4(\log2)/h$ the event $a_n(r)-L_n(r)>h$ implies
$\mathbb EF-F>hn/2$, so \eqref{ep6:fulltail} with $z=h\sqrt n/2$
bounds its probability by
$C\exp\big(-c(h\sqrt n/2)^{\theta_0/(1+\theta_0)}\big)$. This is the
second estimate with $\nu=\theta_0/(2(1+\theta_0))>0$, where
$\theta_0$ is the exponent in \eqref{ep6:tail}; smaller $n$
are absorbed in $C$. Both errors are summable in $n$, so
Borel--Cantelli at rational thresholds gives the almost sure
assertion along any deterministic sequence $r_n$, under any
coupling across dimensions. Almost surely
$1\le N_n(r)\le\binom{2n}n<4^n$, so $0\le L_n(r)\le\log4$ and
$0\le a_n(r)\le\log4$; bounded convergence gives convergence in every
finite $L^p$. The last assertion of
Theorem~\ref{ep6:concentration}, which holds uniformly over all
$(n,r)$ with $a_n(r)$ bounded below by a fixed positive constant,
gives the quantitative bound along $r_n$.
\end{proof}

For $\tau>0$ write
\[
 b_n(\tau,r)=\frac{\log\mathbb E N_n(r)^\tau}{n\tau},
 \qquad b_n(0,r)=a_n(r).
\]
In particular $b_n(1,r)=n^{-1}\log\mathbb E N_n(r)$. Throughout the paper the centering is $a_n(r)$. The
difference between these functions has consequences for sampling
games with a weight proportional to their number of equilibria.

\begin{theorem}[Continuity and simultaneous upper deviations]\label{main:continuity}
For every finite $T>0$ the functions $b_n$ are jointly
equicontinuous on $[0,T]\times[-1,1]$. Couple all games at a
given dimension by the same $X,Y$. Write $\mathcal U_n$ for
the relatively open set of correlations at which all support
systems are regular, as defined in Section~\ref{e6:sec}.
For every $h>0$,
\[
 \Pr\left\{\sup_{r\in\mathcal U_n}
 [L_n(r)-a_n(r)]>h\right\}\le C_h e^{-c_h n}.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{e6:main} proves the simultaneous assertion and
equicontinuity at power zero. Corollary~\ref{e6:powers} gives
joint equicontinuity, using the small-power estimate of
Theorem~\ref{ep6:exp}.
\end{proof}

The order of quantifiers matters. The two tails in
Theorem~\ref{main:conc} apply to a correlation specified before
observing the game. The upper bound in Theorem~\ref{main:continuity}
allows the choice of any regular correlation after observing both
matrices. It supplies no simultaneous lower bound.

\subsection{Related work and proof strategy}
The model, with correlation $r$ between the two payoffs of each
cell, is the one of Berg and Weigt \cite{bw} and Berg \cite{berg}.
Using methods of statistical mechanics, Berg and Weigt computed the
annealed (mean) number of equilibria and the properties of typical
equilibria as functions of the correlation, and Berg computed the
quenched entropy $\lim n^{-1}\mathbb E\log N_n$ by the replica
method. Those calculations are not rigorous, and Berg assumed that
the entropy is self-averaging, that is, that $L_n$ concentrates.
Theorem~\ref{main:conc} proves this concentration around $a_n(r)$,
uniformly in $r$; it does not prove that $a_n(r)$ converges.
McLennan and Berg \cite{mb} determined the asymptotic expected
count for independent payoffs. Rinott and Scarsini \cite{rinott}
studied pure equilibria when the payoffs of a profile may be
dependent, and Roberts \cite{roberts} pure equilibria of games with
common payoffs. There are at most $n$ pure equilibria almost surely
in our model. The logarithm of the total count can therefore have a
positive linear scale only through mixed strategies.

Our earlier texts on the typical count \cite{earlier}, on the second
moment \cite{second} and on independent Gaussian payoffs
\cite{gaussian} motivate the distinction between an average across
games and an average of the logarithm; our text \cite{univ}, combined with the
computer-assisted results of \cite{gaussian}, shows that the typical
rate of \cite{gaussian} holds for independent
payoffs from any absolutely continuous law with mean zero and
variance one. Our companion text
\cite{companion} proves pointwise growth bounds and the exponent of
the mean (its Theorems~1 and~6) and studies the identification of
the limiting rate. It also proves, by a different argument and
uniformly for $|r|\le r_*<1$, concentration of $L_n(r)$ with
inverse-power bounds of every order on both tails and an exponential
upper tail (its Theorems~18 and~19), the comparison of the means at
nearby dimensions (its Theorem~19) and equicontinuity of the means
on compact subintervals of $(-1,1)$ (its Corollary~20). The present
text gives such bounds uniformly on the closed interval $[-1,1]$,
including identical payoffs, zero sum and sequences approaching
either, with a stretched-exponential lower tail. We use the growth bounds of
\cite{companion} only in the application at the end of
Section~\ref{e6:sec}. The proofs of Theorems~\ref{main:conc}
and~\ref{main:continuity} are independent of that text.
Our text \cite{minus} proves with computer assistance that the
means $a_n(r)$ converge at $r=-9/20$, to a constant in
$(0.1981269210,0.1981269238)$, and on an open interval about
$-9/20$ of unspecified length. The text \cite{companion} identifies
the limit near zero sum and, using computer-assisted results of
\cite{gaussian}, near independence; at other fixed correlations
convergence of the means remains open. Our text \cite{dimension}
proves conditions that any failure of convergence of the means
$a_n(r)$ must satisfy; it does not prove convergence, so whether the
limit exists at every correlation remains open.

\paragraph{Why a projection helps.}
Changing an entry can create or remove many equilibria. Instead
choose a random unit direction $v$ and replace the two independent
input columns $Xv,Yv$. For a given equilibrium, two scalar tests
make the rank-one changes nearly invisible to its strategy pair.
Only a tiny proportion pass these tests. The same two restrictions
reappear when the update is reversed. This is the reason the
logarithmic change can have bounded moments.

\paragraph{How the proof is organized.}
Section~\ref{sec:tests} controls the number passing simultaneous
Gaussian tests. Section~\ref{sec:margin6} shows that equilibria
with dangerously small probabilities, slacks or singular values
are scarce relative to the observed count plus a floor.
Section~\ref{ep6:projection} performs the replacement, and
Section~\ref{ep6:entropy} repeats the relevant one-sided bound under
a change of law. It uses Claims~\ref{mg:forward}
and~\ref{mg:reverse}, which are stated separately in
Section~\ref{sec:margin6}.
Section~\ref{s6:sec} gives comparisons across dimensions and, under
a weighted extension that is only sketched there, across support
sizes. To obtain continuity on a fixed
correlation interval, Section~\ref{e6:sec} lets both strategies
move while keeping their supports. The two ingredients are a lower
bound for the conditional Jacobian and a set of feasible strategy
changes of sufficient volume.

\paragraph{Relation to the literature.}
Several tools are standard. The variance bound \eqref{ep6:gap} is
the Efron--Stein inequality \cite{efronstein,steele} applied in a
random orthonormal basis, combined for $0<t<1$ with the
Ornstein--Uhlenbeck (Hermite) form of the Gaussian Poincar\'e
inequality; the moment bound \eqref{ep6:mom} is of the type proved
by Boucheron, Bousquet, Lugosi and Massart \cite{bblm}. The rotation
$Z\cos s+Z'\sin s$ in Lemma~\ref{ep:smallval} is the classical
Gaussian interpolation. Formula \eqref{e6:rice} is a Kac--Rice
formula for the zeros of a Gaussian field \cite{azaiswschebor}. In
spin-glass theory the number of critical points is shown to
concentrate by a second-moment argument where the typical and mean
counts agree \cite{subag}; here they differ at every fixed $r>-1$ by
Theorem~1 of \cite{companion}, so such an argument is not available,
and the projection replacement takes its place. For random
constraint satisfaction problems, concentration of the logarithm of
the number of solutions was obtained by interpolation
\cite{abbemontanari}. What is new here is the counting of survivors
of the replacement in both directions, which makes the logarithmic
change bounded in every $L^p$ although the count itself changes by
large factors.

\paragraph{Conventions.}
Unsubscripted vector norms are Euclidean and matrix norms are
operator norms. Positive constants $c,C$ may change from line to
line. They are uniform in the correlation unless indicated otherwise.
The symbols $X,Y$ and local scalar parameters in auxiliary arguments
are defined anew there. A positive floor means that $e^{\gamma n}$
is added to a count before taking its logarithm.
\section{Small values of sums of Gaussian tests}\label{sec:tests}
We will choose one Gaussian perturbation and test it against many
equilibrium labels at once. Although the tests use the same random
vector, most pairs of their supporting subspaces have a positive
angle. The next lemma translates this separation into a lower-tail
estimate for the number of labels passing the test. Frame dimensions
may grow in the margin argument. Later, two-dimensional frames allow
a bound at all intermediate thresholds.

\begin{lemma}[Growing Gaussian tests]\label{ep:smallval}
Fix $\gamma,\lambda>0$. Let $Z$ be a standard Gaussian vector of
arbitrary finite dimension. Write $f(Z)=\sum_a w_a(V_a^\top Z)$
where each $V_a$ is an orthonormal frame and $0\le w_a\le1$ is
measurable. For each frame at most $e^{\gamma n/3}$ others, including
itself, may fail $\|V_a^\top V_b\|_{\rm op}\le1-\lambda$. Suppose
$\mathbb E f\ge e^{2\gamma n/3}$ and that the dimension of each frame
plus the squared radius of a ball centered at zero containing the
corresponding test is at most $n^{40\eta}$. For all sufficiently small
fixed $\eta>0$ depending on $\lambda,\gamma$ and all large $n$,
\[
 \Pr\{f<e^{-\sqrt n}\mathbb E f\}\le e^{-n^{16\eta}}.
\]
\end{lemma}

\begin{proof}
Put $W=f/\mathbb E f$,
$X(s)=W(Z\cos s+Z'\sin s)$ for an independent copy $Z'$.
Delete exceptional pairs from the kernel $\mathbb EX(0)X(s)$. On
the real line this costs at most $e^{-\gamma n/3}$ since the second
test is at most one. For the other pairs, the joint normal density
has identity diagonal covariance blocks and off-diagonal block
$\cos(s)V_a^\top V_b$. On a fixed strip about the real line the
inverse has bounded norm and the absolute inverse square root of the
determinant is at most the exponential of a constant times the total
frame dimension. Choose the change from the real covariance smaller
than $\lambda/2$ and take the analytic branch positive on the real
line. The density divided by the two standard densities on the test
balls has absolute value at most $\exp(C_\lambda n^{40\eta})$.
Integration and summation give the same bound for the retained kernel.

Write $A=n^{41\eta}$ and $u=\sqrt n$. The Fourier truncation $P$ of
$X$ through degree $n$ obeys, on a smaller strip of half-width $a$,
\[
 \sup_{s\in\mathbb R}\mathbb E|X(s)-P(s)|^2\le e^{-c n},
 \qquad \mathbb E\sup_{|\Im s|\le a}|P(s)|^2\le e^A .
\]
Indeed stationarity identifies the expected squared Fourier
coefficients with those of the kernel. Shift the contour on the
retained kernel and use the real error on the first $2n+1$ coefficients.
For the first estimate subtract their sum from the kernel at zero.
For the second sum their square roots with weights $e^{a|j|}$,
taking $a$ small in terms of the strip and $\gamma$.

For any fixed $C_0$, the probability of $X(0)\ge1/4$ and a circle
fraction at least $e^{-C_0 A}$ with $X(s)\le e^{-u}$ is at most
$e^{-c n^{1/4}}$. Indeed outside an exception of that order the strip
supremum of $P$ is at most $\exp(n^{1/4})$ and its error is at most
$e^{-u}$ at zero and off a circle fraction $\tfrac12 e^{-C_0 A}$,
by Markov's inequality. Divide the circle into $J$ equal intervals
of length $l<a/8$, with $J$ fixed. In one of them $|P|\le e^{-u/2}$
on a fraction at least $q=\tfrac12 e^{-C_0 A}$. Whenever
$|P|\le e^{-b}$ on such a fraction, choose $m=\lfloor b/(C_1 A)\rfloor$
nodes separated by $lq/(3m)$ there by successive deletion.
Lagrange interpolation on that interval and its successor gives
\[
 |P|\le m(6m/q)^m e^{-b}+\exp(n^{1/4})(2l/a)^m
       \le \exp[-b/(2C_1 A)]
\]
for $C_1$ sufficiently large and $n^{1/3}\le b\le u$,
by Cauchy's derivative estimate and the real interpolation remainder.
Take $41\eta(J+2)<1/7$. Starting from $u/2$ the bound iterates
around the circle and contradicts $X(0)\ge1/4$.

Finally take $D=\lceil e^{10 A}\rceil$ independent copies $H_j$ of $Z$
and set $Y(x)=W(\sum_j x_j H_j)$ on the unit sphere in dimension $D$.
Write bars for normalized sphere averages. For fixed $x,y$ the Hermite
expansion bounds $|\operatorname{Cov}(Y(x),Y(y))|$ by
$|x\cdot y|\operatorname{Var}W$. Hence $\operatorname{Var}\bar Y
\le 2e^A/\sqrt D$ and $\mathbb E\overline{Y^2}\le 2 e^A$.
Outside probability $O(e^{-A})$, $\bar Y\ge1/2$ and
$\overline{Y^2}\le e^{3 A}$, so at least $e^{-4 A}$ of the sphere has
$Y\ge1/4$ by Cauchy--Schwarz. If a fraction at least $e^{-A}$
has $Y\le e^{-u}$, draw a uniform orthonormal pair $(x,y)$.
Given $x$, the expected low fraction on $x\cos s+y\sin s$ is
at least $c e^{-A}/\sqrt D$, by the bound $C\sqrt D$ on the sphere's
polar angle density. Thus the chance that the fraction is at least
half this bound is at least half the bound. Requiring also a high
starting point gives probability at least $e^{-12 A}$.
Unconditionally the circle has the law of $X$. The preceding estimate
with $C_0=8$ excludes this case outside probability
$e^{12 A-c n^{1/4}}$. Averaging the low fraction proves the assertion.
\end{proof}

\begin{corollary}[Fixed frames at intermediate thresholds]\label{lem:intermediate}
Let $Z$ be standard Gaussian and
$f(Z)=\sum_\ell w_\ell(V_\ell^\top Z)$ with orthonormal frames of
bounded dimension and $0\le w_\ell\le1$ supported in a fixed
ball. Suppose $\mathbb E f\ge e^{2\gamma n/3}$ and for each frame
all but at most $e^{\gamma n/3}$ others have cross projection norm
at most $1-\lambda$ for a fixed $\lambda>0$. Then there are
$0<\theta_1<1$ and $u_0,c,C>0$, depending only on $\gamma$,
$\lambda$ and the bounds on the frame dimensions and the radius,
such that for all $n\ge1$ and all $u_0\le u\le\sqrt n$,
\begin{equation}\label{ep6:small}
 \Pr\{ f<e^{-u}\mathbb E f\}\le C\exp(-c u^{\theta_1}).
\end{equation}
\end{corollary}
\begin{proof}
Use Lemma~\ref{ep:smallval} with the following parameter changes.
The good-pair kernel is bounded by a constant on a fixed strip
by the fixed radii and dimensions. In the circle proof replace
the parameter $A$ there by $u^{\theta_1}$, the strip supremum cutoff
by $\exp(\sqrt u)$ and the initial low threshold by $e^{-u}$.
The real Fourier truncation error is exponentially small in $n$,
so it remains negligible at these thresholds. If $J$ is the
fixed number of circle intervals in that proof, take
$\theta_1(J+2)<1/8$. Starting with exponent $u/2$, each interpolation
loses at most a factor $C_1 u^{\theta_1}$ in the exponent. The exponent
stays above $u^{3/4}$, so the derivative remainder with the indicated
strip cutoff obeys the same estimate. This gives circle failure
$O(e^{-c\sqrt u})$ for low fraction at least $e^{-8u^{\theta_1}}$.
Using $\lceil\exp(10u^{\theta_1})\rceil$ independent Gaussian vectors
in the final sphere averaging of that lemma gives
\eqref{ep6:small}.
\end{proof}
\section{Relative margins uniform in correlation}\label{sec:margin6}

For an equilibrium with supports $I,J$ of size $k$ let $p,q$ denote
the probability strategies. Use the same symbols for their restrictions
and their extensions by zero. On either support $P$ projects off the
constant. The two matrices
\[
 C_A=P A_{IJ}P,\qquad C_B=P B_{IJ}P
\]
act between the $(k-1)$-dimensional contrast spaces. The interior
margins of this label are its positive probabilities and the least
singular values of $C_A,C_B$ on these spaces. Omit the singular
value tests for $k=1$. Exterior margins are the slacks
$p^\top Aq-(Aq)_i$ for $i\notin I$ and
$p^\top Bq-(B^\top p)_j$ for $j\notin J$.

\begin{theorem}\label{ep6:margin}
Fix $\gamma,\delta>0$. There is $\eta_0>0$ depending on
$\gamma,\delta$ such that for every fixed $0<\eta\le\eta_0$, writing
$D=n^{1-\eta}$ and $Q=e^{\gamma n}+N_n(r)$, there are $c,C>0$
depending only on $\gamma,\delta,\eta$ such that for all $n\ge1$
and all $-1\le r\le1$, except with probability at most
$C\exp(-c\,n^{9\eta})$, at most $Qe^{-D/8}$ equilibria of size at least $\delta n$ have
any margin smaller than $e^{-D}$.
\end{theorem}

The denominator uses the observed count. An estimate relative to the
mean count would allow a typical game to lose all its labels under
a small perturbation. We compare each game to a nearby one by
resampling a small set of rows. A very small interior margin is
unlikely in the reverse experiment, so it suffices to retain enough
of the corresponding labels in the forward experiment. The forward
test must work even when the original active matrix is arbitrarily
ill-conditioned.

\subsection{The plane after withholding rows}

Decrease $\delta$ so that there are at most $e^{\gamma n/4}$
pairs of supports of size below $\delta n$ for all large $n$.
Call the remaining labels large. A label here denotes a support
pair, which can be tested for the equilibrium property. Its
two active tie equations have unique solutions with sum one
almost surely even before testing their signs.

For a large label, fix a set $T$ of $t=o(n)$ rows, let $R=T\cap I$ and write $E$ for
the insertion of the $R$ coordinates into $I$. Put $C=C_A$.
The space on $J$ giving constant row scores on $I\setminus T$ is
\begin{equation}\label{eq:plane6}
 \mathcal V_{I,J,T}=\operatorname{span}\{q,C^{-1}PE\}.
\end{equation}
Indeed the indicated vectors qualify. The $|R|$ columns of
$C^{-1}PE$ are independent contrasts since $R\ne I$, and $q$
sums to one. The dimension is $1+|R|$ almost surely by Gaussian
rank. A perturbation of the rows in $T$ therefore determines the new
$q'$ through the projections of those rows on this plane alone.

\begin{lemma}\label{lem:sep6}
For $t\le n^{1/4}$, except with probability $e^{-\Omega(n)}$,
simultaneously over $T$, orthonormal frames for the planes in
\eqref{eq:plane6}, extended by zero, have cross projection norm
at most $1-\lambda$ for some fixed $\lambda>0$, except for at most
$e^{\gamma n/4}$ other large labels per label. The same holds
after interchanging the players and, simultaneously, in all
rectangular subgames obtained by deleting at most $n^{1/4}$ actions,
with thresholds, floors and the size cutoff $\delta n$ referring to
the original $n$. Each assertion involves a
single payoff matrix, which is standard Gaussian for every $r$, so
the probability bound is uniform in $-1\le r\le1$. At a large equilibrium the
two unit strategy directions have overlap bounded below by a fixed
positive constant with their respective normalized active constants.
\end{lemma}
\begin{proof}
Choose $a=\lceil d n\rceil$ with $0<d<\delta/4$ sufficiently small.
At fixed $I,J,T$ the plane is the kernel of a standard Gaussian
matrix with $|I\setminus T|-1$ rows in orthonormal row contrasts.
It is thus uniformly oriented on $J$. Every unit vector in this
plane has norm at least $\xi>0$ on each subset of $a$ columns of $J$
with the stated simultaneous probability. For a fixed unit coefficient
vector in a Haar orthonormal basis, use a normalized Gaussian on
$J$, discard lengths above $C_0\sqrt n$ and bound the remaining
probability of norm below $2\xi$ on the subset by $(C_d\xi)^a$.
A net of mesh $\xi$ on the coefficient sphere has size $\exp(o(n))$.
Likewise every $a$ rows outside $I$ give scores of contrast norm at
least $\xi'\sqrt n$ on every such unit vector. These rows are
independent of the plane, so use a Gaussian ball in $a-1$ dimensions
and a fine fixed mesh, with $\|A\|\le C_0\sqrt n$ by Gaussian
sphere nets. Taking $C_0$ large, then $\xi,\xi'$ sufficiently small,
permits the union over all labels, subsets and row choices.
In particular all but fewer than $a$ coordinates on each support
have magnitude at least $\xi/\sqrt n$ for its unit direction.
Positivity gives the asserted overlap, using the transposed
argument for the other player.

If two planes contain sufficiently close unit vectors, their
column set differences in both directions have size less than $a$.
Their row differences have size less than $a+t$, since outside
$T$ the first vector gives constant scores on its own rows,
whereas the second has large contrast on any $a$ of those rows
outside its support. The operator norm bound applies to the
difference. There are at most
$(\sum_{j\le a+t}\binom nj)^4\le e^{\gamma n/4}$ such neighbors
for $d$ small. Allowing either orientation of the vectors proves
the cross projection claim.
For a rectangular subgame with at most $n^{1/4}$ deleted actions the
same argument applies to its Gaussian submatrices with the same
constants, and the union over the $\exp(O(n^{1/4}\log n))$ such
subgames is absorbed in the failure probability $e^{-\Omega(n)}$.
The estimates \eqref{mg:geometry} and the spread estimate below hold
in these subgames in the same way.
\end{proof}

\subsection{Two ways to perturb the game}

We prove Theorem~\ref{ep6:margin} first for the interior margins
of $q,C_A$. For $p,C_B$ we will exchange the players. Throughout
the proof subgames use the original $n$ in thresholds and floors.
Set
\[
 \sigma=\sqrt{1-r^2},\qquad
 \theta=\begin{cases}
 \eta,&\sigma\ge \exp(-n^{1-8\eta}/4),\\
 10\eta,&\sigma<\exp(-n^{1-8\eta}/4).
 \end{cases}
\]
Write
\[
 b=n^{-8\theta},\quad c=n^{-12\theta},\quad
 s=e^{-bn},\quad t=\lceil n^{9\theta}\rceil,\quad D_*=n^{1-\theta}.
\]
In particular $D_*\le D$. From here to the end of this section $b$ and $c$ denote these
two powers of $n$, not generic constants. Take $\eta$ small enough that
$10\eta<1/200$ and Lemma~\ref{ep:smallval} applies with exponent
$\theta$ for the fixed separation constants below. Choose a uniform
$t$-subset $T$ of the available rows independently of the game.
In either experiment let $Z$ be an independent standard Gaussian
array on those rows.

\paragraph{One-sided move.}
If $\theta=\eta$, hold $B$ fixed and write
$A=rB+\sigma G$ with $G$ independent standard Gaussian.
Replace $G_T$ by $\sqrt{1-(s/\sigma)^2}G_T+(s/\sigma)Z$.
The old and new games are exchangeable. The change to $A_T$ is
$sH$, where $H=Z-(s/\sigma)G_T/(1+\sqrt{1-(s/\sigma)^2})$.
For a fixed label the strategy $p$ and its column tests are unchanged.

\paragraph{Coupled move.}
If $\theta=10\eta$, write $B=rA+\sigma Y$ and hold $Y$ fixed.
Replace $A_T$ by $\sqrt{1-s^2}A_T+sZ$. Again the games are
exchangeable. The change is $sH$ in $A_T$ and $rsH$ in $B_T$,
where $H=Z-sA_T/(1+\sqrt{1-s^2})$. On the event that the
Gaussian input norms are at most $C_0\sqrt n$,
\begin{equation}\label{mg:nearness}
 \|\operatorname{sgn}(r)B-A\|+1-|r|\le e^{-5D_*}.
\end{equation}
This follows since $n^{1-8\eta}/D_*=n^{2\eta}$.
We will multiply the second payoff by $\operatorname{sgn}(r)$ only
in its active equalities. All inequalities use the true payoffs.

In both cases the conditional shift of $H$ from $Z$ is at most
$n^2 e^{-3bn/4}$ in Frobenius norm on the input norm event.
On any polynomial ball of projections the density ratio thus
differs from one by $o(1)$ uniformly. We can separately require
$\|H\|\le n^2$ with conditional failure $e^{-\Omega(n)}$.
Here and below matrix norms are operator norms unless otherwise
specified. In reverse, given the updated inputs and $T$, the old
rows of $A$ in $T$ have independent Gaussian components of
standard deviation $s$ in every entry. This statement remains
valid in the coupled move at $\sigma=0$.

\subsection{Small coordinates and singular directions}

Use the singular decomposition of $C$ on contrasts. Write $U,V$
for the left and right orthonormal frames of the $m$ singular
values at most $e^{-cn}$ and $\Sigma$ for their diagonal matrix.
Extend the inverse $K$ on the remaining singular spaces by zero,
also on constants. Then
\[
 C^{-1}=K+V\Sigma^{-1}U^\top,\qquad \|K\|\le e^{cn}.
\]
Let $\mathcal X,\mathcal Y$ denote the active indices where
$p_i,q_j$, respectively, are below $e^{-bn/2}$. Call a label
eligible when all its exterior margins exceed $e^{-bn/2}$.

Except with probability $e^{-\Omega(n)}$, simultaneously on
the large equilibrium labels,
\begin{equation}\label{mg:geometry}
 m\le C_1 c^{-1/2},\qquad
 |\mathcal X|+|\mathcal Y|\le C_1/b,\qquad
 \|p\|+\|q\|\le C_1/\sqrt n .
\end{equation}
There are also at most $C_1/b$ exterior margins below $e^{-bn/2}$
per label. To prove the first assertion, $C$ in orthonormal
contrast bases is a standard Gaussian square. If it has at least
$h$ small singular values, select $h$ rows of their right
$h$-frame giving the largest absolute minor. By Cramer's rule
every row of the frame is a linear combination of the selected
rows with coefficients bounded by one. Hence the inverse minor
has norm at most $n$, since the frame is an isometry. Project
the selected $h$ columns of $C$ off the others. Their projected
operator norm is at most $n e^{-cn}$ by the singular relations.
For fixed indices the projected matrix has $h^2$ independent
standard normal entries in an orthonormal basis given the other
columns. The probability is at most $(C_2 n e^{-cn})^{h^2}$.
Use $h=\lceil C_3 c^{-1/2}\rceil$ and sum over choices.

Each unit strategy is marginally a Haar line before testing
positivity. Represent it by normalizing a Gaussian vector of
length at most $C_3\sqrt n$ off an exponentially small exception.
If $h$ specified probabilities are below the cutoff, the associated
Gaussian entries have magnitude at most $C_3 n e^{-bn/2}$ since
each strategy has norm at least $1/\sqrt n$. For $h$ specified
exterior slacks in the cutoff interval the probability is at most
$(C_2\sqrt n e^{-bn/2})^h$ by conditioning on the active
matrices and using disjoint fresh cells. Use $h=\lceil C_3/b\rceil$
and take $C_3$ large enough for all these bounds to absorb the
exponentially many choices. The last assertion of
\eqref{mg:geometry} follows from Lemma~\ref{lem:sep6} and
the normalization of probabilities.

\paragraph{Two spaces for the perturbation.}
For $R=I\cap T$ and its insertion $E$ use
\begin{align}
 \mathcal L&=\operatorname{span}\{p,U,K^\top e_j\ (j\in\mathcal Y)\},
 \nonumber\\
 \mathcal R&=\operatorname{span}\{\mathbf1_J,q,V,
                 K e_i\ (i\in\mathcal X\cup R)\}. \label{mg:spaces}
\end{align}
Here $e_i,e_j$ are coordinate vectors. The space $\mathcal R$
contains \eqref{eq:plane6}. Except with probability $e^{-\Omega(n)}$,
every unit vector in either space has norm at least $\xi>0$ on
each subset of $a=\lceil dn\rceil$ coordinates on its support side,
decreasing $\xi$ if necessary. This holds for every $R$ of size at
most $t$. Indeed prescribe $\mathcal X,\mathcal Y,R$ and the
number $m$ of least singular directions within the indicated
bounds \emph{before} applying the tests. The spaces enlarged by
their respective constants are invariant in law under orthogonal
changes fixing the constant. This uses simultaneous left or right
rotations of the active pair of Gaussian matrices and the
equivariance of the tie solutions before sign testing. The
contrast parts are therefore Haar given their dimensions,
which are $O(n^{9\theta})$.

For a fixed unit coefficient vector in a basis consisting of the
normalized constant and a Haar contrast frame, a contrast
coefficient norm below $\sqrt d/4$ gives norm at least $\sqrt d/2$
on any such subset. Otherwise project the restriction off the
subset constant. In the normalized Gaussian representation,
discard lengths above $C_3\sqrt n$. A norm below $2\xi$ now
requires a Gaussian ball in $a-1$ dimensions of radius
$8\xi C_3\sqrt{n/d}$. Its probability is at most
$(C_d\xi)^{a-1}$. A net of mesh $\xi$ costs $\exp(o(n))$,
so the asserted estimate follows by a union bound.

\paragraph{Which tests need separation.}
In the one-sided move it will be enough to decide survival of the
new active strategy $q'$ on \eqref{eq:plane6}. We use the larger
space $\mathcal R$ only to estimate a probability for that plane.
The coupled move requires tests on $\mathcal R$ itself. To see
separation for this move, pad the spaces by zero outside $J$.
Column sets differing by at least $a$ in either direction give
cross projection norm bounded away from one by the preceding
spread estimate.

For fixed $J$ the number of equilibrium labels in the coupled case
is at most $\exp(O(b^{-1}\log n))$ on the good geometry.
Write $v=p^\top A q$. The scores against $q$ are all at most $v$.
On $J$, $p^\top A$ differs entrywise from $v$ by at most
$2e^{-5D_*}$ by \eqref{mg:nearness} and the column ties.
For another label $(\widetilde p,\widetilde q)$ with the same $J$,
the two crossed averages therefore imply
\[
 |v-\widetilde v|\le 2e^{-5D_*},\qquad
 0\le v-\widetilde p^\top A q\le4e^{-5D_*}.
\]
Each added row of the other label has either first-label slack
or second-label probability below $e^{-bn/2}$ since
$4e^{-5D_*}<e^{-bn}$. There are only $O(1/b)$ such rows.
Counting possible row sets proves the multiplicity bound.
Thus each frame has at most
$\exp(O(b^{-1}\log n))(\sum_{j\le a}\binom nj)^2\le e^{\gamma n/3}$
exceptional partners for $d$ sufficiently small.

\paragraph{Coverage by the random rows.}
Call the label covered if
\begin{equation}\label{mg:coverage}
 \|E^\top l\|\ge\frac{\xi}{2\sqrt n}\|l\|
                      \qquad(l\in\mathcal L).
\end{equation}
For a fixed large equilibrium on the good geometry the conditional
probability of failing coverage is $e^{-\Omega(t)}$ over $T$.
Indeed each unit vector of $\mathcal L$ has at least $k-a$
coordinates of magnitude at least $\xi/\sqrt n$. Sample without
replacement and use a net of mesh $\xi/(2\sqrt n)$ costing
$\exp(O(n^{8\theta}\log n))$ since $\mathcal L$ has dimension
$O(n^{8\theta})$. Markov on the missed fraction shows that at
least half of any specified nonempty collection are covered,
with the same failure bound. The collection is fixed given the
old game, before choosing $T$.

\subsection{Forcing the active probabilities to stay positive}

Fix the old game on the good geometry, the sampled $T$ and a
covered eligible large equilibrium. We construct a sufficient test
for retaining this label, subject to $\|H\|\le n^2$. The test uses
only the projections of the fresh rows of $Z$ on the space indicated
above for the appropriate move. The combined norm of the tested
projections is at most $n^{11\theta}$ and the conditional probability
is at least $e^{-D_*/100}$. The bound on $\|H\|$ will be imposed
only after counting tests.

\paragraph{Solving the contrast equations.}
Temporarily restrict $H$ to $R,J$ and put
$p_R=E^\top p$, $U_R=E^\top U$. Seek $q'=q+sg$ with $g$
a contrast. Also introduce an auxiliary contrast $f$ solving
\[
 Cg=-PEH(q+sg),\qquad C^\top f=-PH^\top(p_R+sE^\top f).
\]
The first equation is exact. The second will approximate the
increment of $p$ in the coupled move. In the one-sided move
we can still use this auxiliary equation in a sufficient event,
even though $p$ then stays fixed. Define
\[
 W=HV,\qquad B_0=\mathrm{Id}+sHKE,\qquad
 M=\Sigma+sU_R^\top B_0^{-1}W .
\]
With the indicated inverses, the solutions are
\begin{align}
 M w&=-U_R^\top B_0^{-1}Hq,&
 z&=B_0^{-1}(Hq+sWw),&g&=-KEz+Vw,\nonumber\\
 M^\top h&=-W^\top B_0^{-\top}p_R,&
 u&=B_0^{-\top}(p_R+sU_R h),& f&=-K^\top H^\top u+Uh .
 \label{mg:woodbury}
\end{align}
Indeed $z=H(q+sg)$ and $u=E^\top(p+s f)$. Resolve first on
the strong singular spaces, then on the weak ones, obtaining
$\Sigma w=-U_R^\top z$ and $\Sigma h=-W^\top u$.
The homogeneous system gives uniqueness. With $m=0$ omit all
weak equations and restrictions.

\paragraph{Choosing the target increments.}
Put
\[
 f_*=n^{-20}P\mathbf1_{\mathcal X},\qquad
 g_*=n^{-20}P\mathbf1_{\mathcal Y},\qquad
 \bar h=U^\top f_*,\qquad \bar w=V^\top g_* .
\]
By \eqref{mg:coverage} there is a vector $\bar z$ of norm at most
$n^{-16}$ with $l^\top E\bar z=-l^\top Cg_*$ on $\mathcal L$,
since the required right inverse has norm at most $2\sqrt n/\xi$.
Thus $U_R^\top\bar z=-\Sigma\bar w$ and
$-KE\bar z+V\bar w$ agrees with $g_*$ on $\mathcal Y$.
Also $[U_R,p_R]$ has least singular value at least $n^{-2}$.
Before restriction its least singular value is at least a constant
times $n^{-1/2}$ by the constant component of $p$, since
$\|p\|\le1$. Now use \eqref{mg:coverage}.
Consequently there is a matrix $W_*$ of Frobenius norm at most
$n^{-3}$ with
$U_R^\top W_*=n^{-6}\mathrm{Id}$ and $p_R^\top W_*=0$.

\paragraph{Gaussian costs.}
For the probability calculation work on the projections on
$\mathcal R$ in both cases. We may first take $H$ standard Gaussian
by the shift bound on the test ball. Within $\mathcal R$ the
projections of $H_0=H(P-VV^\top)$, $W=HV$ and
$H\mathbf1_J/\sqrt k$ are independent. Here $H_0$ is used only
on the tested subspace. All matrix tolerances in the three steps
below are Frobenius tolerances.
\begin{enumerate}
\item On $\mathcal A=\operatorname{span}\{K e_i:i\in\mathcal X\}$
require the projections of $H_0^\top p_R$ and $-C^\top f_*$
to agree to within $e^{-2cn}$. The standard deviation on this space
is $\|p_R\|\ge n^{-2}$ and the standardized center has norm at
most one. Bound the combined tested norm of $H_0$ by $n^{10\theta}$.
This last condition costs at most a factor two since the remaining
orthogonal coordinates stay standard and there are $O(n^{18\theta})$
coordinates in all. The negative log cost is at most
$2cn|\mathcal X|+O(n^{18\theta}\log n)$. Now $B_0$ is fixed
with $\|B_0-\mathrm{Id}\|\le s n^2e^{cn}$.

\item Require
\[
 \|W-W_*\|\le n^{-12},\qquad
 \|W^\top B_0^{-\top}(p_R+sU_R\bar h)+\Sigma\bar h\|
                         \le s n^{-100}.
\]
The vector multiplying $W^\top$ has norm at least $n^{-2}/2$.
The residual at $W_*$ is smaller than every inverse power of $n$
by the bounds on $\|\Sigma\|$ and $\|B_0-\mathrm{Id}\|$.
A center within $n^{-13}$ of $W_*$ therefore makes the residual
zero. Take combined radius $s n^{-101}$ on the $m$ orthogonal
scalar projections in this restriction and $n^{-14}$ on the
remaining coordinates about that center. The negative log cost
is at most $bnm+O(n^{18\theta}\log n)$.
Since $\|U_R^\top B_0^{-1}W-n^{-6}\mathrm{Id}\|\le 2n^{-12}$
and $\Sigma$ is nonnegative diagonal, $\|M^{-1}\|\le2n^6/s$.
Consequently $\|h-\bar h\|\le2n^{-94}$.

\item With $z_*=B_0^{-1}(Hq+sW\bar w)$ require
\[
 \|z_*-\bar z\|\le e^{-2cn},\qquad
 \|U_R^\top(z_*-\bar z)\|\le s n^{-100}.
\]
The free vector $H\mathbf1_J/\sqrt k$ enters $Hq$ with coefficient
$1/\sqrt k$. Its center giving $z_*=\bar z$ has norm
$O(n^{10\theta})$ by $\|q\|=O(n^{-1/2})$.
In $z_*$ coordinates use radii $s n^{-101}$ on the span of $U_R$
and $e^{-2cn}/2$ on the orthogonal complement. The map back to
the free vector has singular values between $\sqrt k/2$ and
$2\sqrt k$. The negative log cost is at most
$bnm+2cnt+O(n^{20\theta}+n^{18\theta}\log n)$.
Since $M(w-\bar w)=-U_R^\top(z_*-\bar z)$ we obtain
$\|w-\bar w\|\le2n^{-94}$ and $\|z-\bar z\|\le2e^{-2cn}$.
\end{enumerate}
These probability bounds follow from the ball volumes times the
minimum Gaussian densities, using volume at least $(2u/\sqrt j)^j$
for radius $u$ in dimension $j$. Their total cost is $o(D_*)$
because $bm=O(n^{-2\theta})$, $ct=O(n^{-3\theta})$ and
$c|\mathcal X|=O(n^{-4\theta})$. Bound any remaining projections
on $T\setminus R$ by $n^{10\theta}$ in combined norm at another
factor of at most two. The complete tested projection of $Z$
has norm at most $n^{11\theta}$, including the tiny shift.

\paragraph{Verification for both moves.}
On $\|H\|\le n^2$, \eqref{mg:woodbury} gives
$\|u-p_R\|\le s n^4 e^{cn}$. For $i\in\mathcal X$ the first
restriction and projection on the strong left space by
$K^\top C^\top$ give
\[
 |f_i-(f_*)_i|\le 2n^{-94}+e^{-cn}+s n^6 e^{2cn}.
\]
For $j\in\mathcal Y$ we similarly have
$|g_j-(g_*)_j|\le2n^{-94}+2e^{-cn}$. The positive targets on these
sets are at least $n^{-20}/2$. Moreover $\|f\|+\|g\|\le n^5 e^{cn}$.
The bound on $g$ and its positive increments hold already on the
tested projections, since the first line of \eqref{mg:woodbury}
uses only those projections.

For the one-sided move use as the actual test that the projections
on \eqref{eq:plane6} have combined norm at most $n^{11\theta}$,
that $q'$ exists uniquely, is strictly positive on $J$, and
$\|q'-q\|\le n^5s e^{cn}$. The event constructed on the enlarged
space implies this test, whose decision needs only the smaller
space. For the coupled move use the three restrictions above,
including the combined radius bound on all the tested projections
of $Z$ on $\mathcal R$.
To justify the approximation of $p$, put
$\widehat B=\operatorname{sgn}(r)B$ and $\rho=|r|$. The actual
increment $f'$ of $p$ satisfies
\[
 [P\widehat B_{IJ}P+\rho sPEHP]^\top f'=-\rho P H^\top p_R .
\]
The inverse of $C+sPEHP$ on contrasts has norm at most
$n^{O(1)}/s$ on the tests and the norm event. Indeed for right
side $y$ the solution is $K(y-sEz)+Vw$ with
\[
 z=B_0^{-1}(HK y+Ww),\qquad
 M w=U^\top y-sU_R^\top B_0^{-1}HK y .
\]
Use $\|M^{-1}\|\le 2n^6/s$, $\|B_0^{-1}\|\le2$ and $s e^{cn}=o(1)$.
By \eqref{mg:nearness} the inverse for $f'$ has at most twice
this bound. Subtracting the two equations and using the bound
on $f$ gives $\|f'-f\|\le e^{-3D_*}$ for large $n$.
This preserves the positive increments. In both moves the remaining
active probabilities and all unused slacks change by at most
$n^{O(1)}s e^{cn}=o(e^{-bn/2})$. They retain their strict signs.
This proves the test assertion for every covered eligible label.

\subsection{Forward and reverse counting}

The proof of Theorem~\ref{ep6:margin} rests on two claims about one
perturbation, a forward retention estimate and a reverse per-label
bound. Section~\ref{ep6:entropy} uses them again. Both concern a
fixed rectangular subgame obtained from the game by $O(1/b)$
deletions; the update acts on its rows in $T$ as in either move
above, and the regime (one-sided or coupled) is chosen from the
deterministic $r$. Call the old inputs good if their Gaussian norms
are at most $C_0\sqrt n$ and they satisfy \eqref{mg:geometry}, the
spread estimate for $\mathcal L$ and $\mathcal R$ for every $R$ with
$|R|\le t$, and the separation of Lemma~\ref{lem:sep6}, hence also
\eqref{mg:nearness} in the coupled move and the multiplicity bound
above.

\begin{claim}[Forward retention]\label{mg:forward}
Let $n$ be large depending on $\gamma,\delta,\eta$, and fix a
rectangle as above and good old inputs. For every collection of at
least $e^{3\gamma n/4}$ eligible large equilibrium labels of the
rectangle that is a function of the old game alone, with conditional
probability at least $1-e^{-\Omega(t)}$ over $T$ and $Z$, at least
an $e^{-D_*/50}$ fraction of the collection are covered and remain
equilibrium labels of the updated rectangle. The constants do not
depend on $r$.
\end{claim}
\begin{proof}
Every step below is conditional on the old game and uses only the
listed properties of it. At least half of the collection are
covered except with probability $e^{-\Omega(t)}$ over $T$, by the
coverage estimate. For such a $T$ apply
Lemma~\ref{ep:smallval} with exponent $\theta$ to the tests of
those covered labels; they depend only on $Z$. Their frames are
direct sums over $T$ of frames for \eqref{eq:plane6} or
$\mathcal R$, so the cross projection norms are unchanged. The
dimensions are $O(n^{18\theta})$, the squared radii at most
$n^{22\theta}$, and the sum of probabilities is at least
$e^{2\gamma n/3}$. Applying the norm bound $\|H\|\le n^2$ after
this estimate shows that at least an $e^{-D_*/50}$ fraction of the
original collection survive as covered labels, with conditional
failure $e^{-\Omega(t)}$.
\end{proof}

\begin{claim}[Reverse per-label bound]\label{mg:reverse}
In the joint law of the old game, the set $T$ and the updated game,
in either move and for every value of the updated inputs and of $T$,
the following holds for each large support pair $(I,J)$ of the
rectangle. Conditionally on the updated inputs and $T$, the
probability that in the old game $(I,J)$ is a covered equilibrium
label, the old inputs are good, and $q_j<e^{-D}$ for some $j\in J$
or the least singular value of $C_A$ on contrasts is below
$e^{-D}$, is at most $n^{O(1)}e^{-D}/s$. The $O(1)$ does not depend
on $r$, on the updated inputs or on $T$.
\end{claim}
\begin{proof}
We impose the old-game requirements as events, without conditioning
on them. Recall that, given the updated inputs and $T$, the old rows
of $A$ in $T$ are fixed vectors plus $s$ times independent standard
Gaussian arrays, in both moves.

If the old least singular value was below $e^{-D}$, its unit
left vector lies in $\mathcal L$ and by \eqref{mg:coverage}
has magnitude at least $n^{-2}$ at some $\ell\in R$. Subtract a
fixed active row outside $R$ from every other active row and
project the differences onto column contrasts. Take a unit
normal in that contrast space to all these differences except
the one at $\ell$. Since the left vector sums to zero, the
singular relation forces the remaining difference to have
projection of magnitude at most $n^2e^{-D}$ on this normal.
Conditional on the other rows, that projection is Gaussian of
standard deviation $s$.

If $q_j<e^{-D}$, then $j\in\mathcal Y$, so
$C^{-\top}Pe_j\in\mathcal L$ with norm at least
$\|Pe_j\|/\|C\|$. By coverage some coordinate $\ell\in R$
has magnitude at least $n^{-3}$. Conditional on the other
coordinates, $q_j$ is affine in the component of row $\ell$
along $\mathbf1_J/\sqrt k$. This component leaves $C$ unchanged
and has slope in the formula for $q_j$ equal to
$-e_j^\top C^{-1}Pe_\ell/\sqrt k$. Again the free component
has standard deviation $s$. Taking the union over possible
$\ell,j$, the two estimates give the asserted upper bound
$n^{O(1)}e^{-D}/s$. Nothing in these bounds depends on $r$, also
at $\sigma=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ep6:margin}]
Work first in a fixed rectangle with $O(1/b)$ deletions, denoting
its floored count also by $Q$. Condition on good old inputs.
We will use Claim~\ref{mg:forward} for all eligible large labels and
then for the subcollection with a bad $q$ or $C_A$ margin.

\paragraph{Adding an action.}
Let $Q_-$ denote the floored count before adding a single action
to a subgame, and $Q_+$ the count afterwards. When
$Q_-\le 2e^{\gamma n}$ the floor gives $Q_+\ge Q_-/2$.
Otherwise a fixed positive fraction of $Q_-$ consists of large
labels. For a row addition, each such label survives if the
new row's projection along $q/\|q\|$ falls between one and two
units below its unit-direction tie. These unit ties are bounded by
$\|A\|/\sqrt k\le C_0/\sqrt\delta$, since the tie is the average of
the $k$ active scores. Given the subgame each interval thus
has probability bounded below on the norm event. The directions
satisfy Lemma~\ref{lem:sep6} with $T$ empty. Lemma~\ref{ep:smallval}
gives $Q_-\le Q_+\exp(\sqrt n+O(1))$ off an exception of
probability $e^{-\Omega(n^{16\theta})}$. Column additions use
the transposed argument. Summing over all subgames obtained by
at most $C_1/b+2$ deletions and all single additions costs
$\exp(O(n^{8\theta}\log n))$. Consequently each subgame count
is at most the full floored count times $\exp(O(\sqrt n/b))$.

For an added action the slack at a fixed smaller-game equilibrium
has conditional density bounded by $\sqrt{n/(2\pi)}$, since the
opponent's strategy norm is at least $1/\sqrt n$.
For $z=e^{-bn/2}$ or $e^{-D}$ the expected fraction of $Q_-$
with new slack in $[0,z]$ is at most $\sqrt{n/(2\pi)}z$.
Markov's inequality at $z^{3/4}$, the addition estimate and a
union over actions show that in each rectangle at most
$Qz^{1/2}$ labels have any exterior margin this small.
The simultaneous failure probability is $e^{-\Omega(t)}$ or
smaller since $bn\gg t\gg n^{8\theta}\log n$.

\paragraph{Comparing the two counts.}
Let $Q'$ refer to the updated rectangle. If $Q>2e^{\gamma n}$,
a fixed fraction of $Q$ consists of eligible large equilibria.
Claim~\ref{mg:forward}, applied to all eligible large labels, then
gives $Q'\ge Qe^{-D_*/40}$
with failure probability $e^{-\Omega(t)}$. Below the cutoff
the floor suffices. By exchangeability the same bound holds
with the two counts interchanged.

\paragraph{Reversing the perturbation.}
Sum Claim~\ref{mg:reverse} over the updated large labels. Since
$s=e^{-bn}$ and $bn=o(D)$, conditional Markov shows that at most
$Q'e^{-D/2}$ updated labels satisfy the event of that claim, except
with probability $e^{-D/3}$.
If the old eligible bad collection exceeded $Qe^{-D/3}$,
its size would exceed $e^{3\gamma n/4}$. Claim~\ref{mg:forward}, applied
to that collection, would retain at least $Qe^{-D/3-D_*/50}$ such
labels, contradicting the reverse estimate since
$Q'\le Qe^{D_*/40}$. Thus the old count is bounded as claimed
off probability $e^{-\Omega(t)}$. This last assertion concerns
the old game alone.

\paragraph{Removing eligibility.}
For each large equilibrium delete its at most $C_1/b$ unused
actions with margins below $e^{-bn/2}$. The label becomes
eligible with unchanged active equations. Sum the preceding
bound over the rectangles, restoring the full denominator
at total cost $\exp(O(n^{8\theta}\log n+\sqrt n/b))=e^{o(D)}$.
The simultaneous failure bound remains $e^{-\Omega(t)}$.
Repeat with the players interchanged for $p,C_B$, and include
the exterior bound at $z=e^{-D}$. These estimates give the
claimed $Qe^{-D/8}$ bound. Both moves have $t\ge n^{9\eta}$,
including at $r=\pm1$.
\end{proof}
\section{Concentration by replacing one random projection}\label{ep6:projection}

An update of a single column in a random orthogonal basis is a
rank-one change to both payoff matrices. To preserve a label, two
scalar projections can be required to be extremely small. The
fraction of labels retained by these tests is itself extremely small.
The key is that each retained label passes the corresponding
tests in reverse, up to a factor controlled by two scalar
denominators. Thus the small fraction cancels in a comparison of
\emph{total} counts.

Use $G_1=X,G_2=Y$ for the independent Gaussian inputs and
$A=G_1,B=rG_1+\sqrt{1-r^2}G_2$. Write
$F=\log Q=\log(e^{\gamma n}+N_n(r))$. Let $v$ be uniform on the
unit sphere in $\mathbb R^n$, independently of the game.
For $0\le t<1$, set $s=\sqrt{1-t^2}$ and use independent fresh
standard Gaussian vectors $H_1,H_2$ for the update
\begin{equation}\label{ep6:step}
 G'_j=G_j+\big[(t-1)G_jv+sH_j\big]v^\top,\qquad j=1,2.
\end{equation}
Write $F'$ for the resulting logarithm. Given $v$, the update
acts only on $G_1v,G_2v$. It is exchangeable under the original
input law. In the reverse update the fresh vectors are again
independent standard Gaussians independent of $G'_1,G'_2,v$.

\begin{theorem}\label{ep6:concentration}
For every fixed $\gamma>0$ and $1\le p<\infty$, uniformly for
$-1\le r\le1$ and $0\le t<1$,
\[
 \|F'-F\|_p\le C_{\gamma,p},\qquad
 \|F-\mathbb E F\|_p\le C_{\gamma,p}\sqrt n .
\]
In particular $L_n(r)-a_n(r)$ tends to zero in every finite
$L^p$, uniformly on the closed correlation interval. The
probability of an absolute deviation above any fixed positive
threshold is at most $C\exp(-c\,n^{\theta_0/(2(1+\theta_0))})$
uniformly there, with $\theta_0$ from \eqref{ep6:tail} and $c,C$
depending on the threshold.
For every $b_*>0$ and $1\le p<\infty$ there is $C_{b_*,p}$ such that
$\|L_n(r)-a_n(r)\|_p\le C_{b_*,p}\,n^{-1/2}$ for all $n$ and all
$r\in[-1,1]$ with $a_n(r)\ge b_*$. In particular
$\|L_n(r_n)-a_n(r_n)\|_p=O(n^{-1/2})$ along every deterministic
sequence with $\liminf_n a_n(r_n)>0$.
\end{theorem}

\subsection{The effect of a single update}
We now show that for some positive constants $c,C,\theta_0$
depending only on the floor parameter $\gamma$ (through
$\delta,\eta,\lambda$, which are chosen from $\gamma$),
\begin{equation}\label{ep6:tail}
 \Pr\{|F-F'|>z\}\le C e^{-c z^{\theta_0}}
 \qquad (z\ge0).
\end{equation}
We prove this uniformly in $t$ up to one. First we obtain a lower
bound on the number of old labels that survive. We then estimate
the number of possible predecessors conditional on the new game.

\paragraph{The forward tests.}
Take $\delta>0$ small enough for at most $e^{\gamma n/4}$ support
pairs outside $\delta n\le k\le(1-\delta)n$ for all large $n$. Take
$D=n^{1-\eta}$ from Theorem~\ref{ep6:margin} with $\eta$ as in that
theorem (in particular $\eta<1/4$)
and put $\omega=e^{-4D}$. Work on its good event and the good
geometry of Lemma~\ref{lem:sep6} on both sides with no withheld
rows. Include $\|A\|,\|B\|\le C\sqrt n$. Call a label good when
its size belongs to this interval and all its margins are at
least $e^{-D}$. If $Q>2e^{\gamma n}$ then at least $Q/3$ labels
are good. We only need to prove $F-F'\le 22u+O(1)$ in this
case since otherwise the floor suffices.

For $M=A,B$ write $M'=M+d_Mv^\top$. In
\eqref{ep6:step} let $H_A=H_1$, $H_B=rH_1+\sqrt{1-r^2}H_2$, so
$d_M=-(1-t)Mv+sH_M$. Use an auxiliary experiment with independent
standard Gaussian vectors $g,z_1,z_2$, taking
\[
 v=g/\|g\|,\qquad H_j=\sqrt n\,z_j/\|g\|\quad (j=1,2).
\]
Write $z_A,z_B$ for the analogous linear combinations.
Let $x=p/\|p\|,y=q/\|q\|$ be the two unit directions of a good
label, extended by zero. With $\alpha=(1-t)/s\in[0,1]$, require
\begin{equation}\label{ep6:pins}
 |\ell_1|=|g^\top y|\le\omega,\qquad
 |\ell_2|=\left|z_B^\top x-\alpha x^\top B g/\sqrt n\right|
                      \le\omega .
\end{equation}
These are two linear Gaussian tests with covariance eigenvalues
bounded above and below uniformly. The same holds for the four
tests of two labels except on the union of their two neighbor
lists from Lemma~\ref{lem:sep6}. Indeed the $z_B$ component
bounds the norm of the two coefficients on the second tests
from below up to a fixed factor. Their contribution to the $g$
component is bounded by a fixed multiple of those coefficients.
The separated $y$ directions then bound the remaining coefficients.
Consequently the orthonormal frames for these pairs of scalar tests
are separated in the sense of Corollary~\ref{lem:intermediate},
the neighbor lists being those of Lemma~\ref{lem:sep6}, with at most
$2e^{\gamma n/4}$ exceptional partners per label.

The probability of \eqref{ep6:pins} lies between two fixed positive
multiples of $\omega^2$. Its test on the orthonormal frame lies
in a fixed ball. Hence its sum over good labels has conditional
mean at least $cQ\omega^2\ge e^{2\gamma n/3}$. By the Gaussian
estimate \eqref{ep6:small}, for $u_0\le u\le\sqrt n$ we obtain,
except with conditional probability at most $C\exp(-c u^{\theta_1})$,
the lower bound
\begin{equation}\label{ep6:many}
 \#\{\text{good labels passing both tests}\}\ge cQ\omega^2 e^{-u}.
\end{equation}

\paragraph{The two denominators.}
For $M=A,B$ extend the operator $C_M^{-1}$ to an $n$ by $n$
matrix $K_M$ by projecting off the constant on $I$, applying
the inverse, and extending by zero from $J$, ignoring coordinates
outside $I$. Put
\begin{equation}\label{ep6:den}
 D_M=1+v^\top K_M d_M .
\end{equation}
Require $|D_A|,|D_B|\ge e^{-10u}$. To bound the loss, restrict to
the common event $\sqrt n/2\le\|g\|\le2\sqrt n$ and
$\|z_1\|,\|z_2\|\le 2\sqrt n$ of exponentially high probability.

\paragraph{A dimension-free denominator estimate.}
We give an elementary Gaussian polynomial bound first. For any
quadratic polynomial $P_0$ in independent standard normals with
$\|P_0\|_2\ge c_0>0$ and $0<h<1$,
\begin{equation}\label{ep6:poly}
 \Pr\{|P_0|\le h\}\le C_{c_0}h^{2/5}.
\end{equation}
Write $V_0=\operatorname{Var} P_0$. If $V_0\le h^{2/5}$, the mean
is bounded away from zero for small $h$, and Chebyshev suffices.
Otherwise diagonalize the quadratic part, writing
$P_0=a+\sum_j(\lambda_j Z_j^2+b_j Z_j)$.
Its characteristic function has modulus
\[
 \prod_j(1+4\lambda_j^2 w^2)^{-1/4}
 \exp\left(-\frac12\sum_j\frac{b_j^2 w^2}{1+4\lambda_j^2 w^2}\right)
 \le (1+2V_0 w^2)^{-1/4}.
\]
Indeed take inverse fourth powers, use $e^z\ge1+z$ on each factor,
then multiply. Bound the indicator by
$e^{1/2}\exp(-P_0^2/(2h^2))$ and use the Gaussian Fourier formula.
The bound is $O(h^{1/2}V_0^{-1/4})$, proving \eqref{ep6:poly}.

In the auxiliary experiment the polynomial for the denominator is
\[
 P_M=\frac{\|g\|^2}{n}D_M
 =\frac{\|g\|^2}{n}
  +\frac{s}{\sqrt n} g^\top K_M z_M
  -\frac{1-t}{n} g^\top K_M M g .
\]
We claim that its conditional $L^2$ norm, given any values
$|\ell_1|,|\ell_2|\le\omega$, is bounded below uniformly.
First $\operatorname{tr}(K_M M)=k-1$ because its image lies in
the active column contrast space and it is the identity on that
space. Thus $\mathbb E P_M=1-(1-t)(k-1)/n\ge\delta$ before
conditioning. Conditioning the Gaussian input $(g,z_1,z_2)$ on
two linear forms with the stated values removes a rank-two
orthogonal projection from its covariance and adds a mean of
norm at most $C\omega$. The change in the expectation of the
quadratic is therefore at most
\[
 C\left(n^{-1}+\frac{s\|K_M\|}{\sqrt n}\right),
\]
using $\|M\|\le C'\sqrt n$, $1-t\le s$ and the operator norm of
the symmetric quadratic form. This proves the claim when
$s\|K_M\|/\sqrt n$ is sufficiently small.

For the other case use the spread of the original two unit vectors
from the proof of Lemma~\ref{lem:sep6}. Their overlaps with the
normalized constants on their positive supports are at least
$c_\delta>0$, by summing the positive coordinates of size at least
$c'/\sqrt n$. Given $g$ and the two scalar tests, $z_M$ has
covariance at least the projection off $x$. Hence
\[
 \operatorname{Var}(P_M\mid g,\ell_1,\ell_2)
 \ge c_\delta^2 (s^2/n)\|K_M^\top g\|^2 .
\]
Also the covariance of $g$ given the two forms is at least
$cP_{y^\perp}$. Indeed conditioning first on $\ell_1$ leaves
that projection as covariance, and $\ell_2$ is a linear observation
of bounded coefficient norm with independent unit Gaussian noise.
On the active column contrasts the projected quadratic form is
bounded below by $c_\delta^2$ times the squared norm, by the
overlap for $y$. Consequently
\[
 \mathbb E[\|K_M^\top g\|^2\mid\ell_1,\ell_2]\ge c'\|K_M\|^2 .
\]
Taking conditional expectations proves the claimed uniform
lower bound on the second moment. This argument permits either
$M$ even when $r=1$ or $r=-1$.

The conditional Gaussian can be parametrized on its affine
support by independent standard normals. Apply \eqref{ep6:poly}
there with $h=4e^{-10u}$. On $\|g\|\le2\sqrt n$, a denominator
failure implies $|P_M|\le h$. Thus the loss in expected hits on
the common event is at most $C Q\omega^2 e^{-4u}$. By Markov's
inequality at least half the lower bound in \eqref{ep6:many} is retained after both
denominator tests, except with probability $O(e^{-3u})$ in
addition to the norm and small-value exceptions.

\paragraph{Returning to the exchangeable experiment.}
Under the original experiment introduce an independent Gaussian
length so that $g$ is again standard with direction $v$. In both
experiments put $\rho=n/\|g\|^2$. Given $g$, the original density
relative to the auxiliary one in $H_1,H_2$ has log
\begin{equation}\label{ep6:rn}
 n\log\rho+\tfrac12(\rho^{-1}-1)(\|H_1\|^2+\|H_2\|^2).
\end{equation}
In \eqref{ep6:rn} restrict the three squared lengths
under the original law to differ from $n$ by at most
$\sqrt{n u^{\theta_1/2}}$. The complement has probability
$O(\exp(-c u^{\theta_1/2}))$ by the chi-square moment generating
function. On this event the log density ratio is $O(u^{\theta_1/2})$,
absorbed by the auxiliary failure bound $C\exp(-c u^{\theta_1})$.
Both the forward tests and the denominator bounds are now
interpreted with $z_j=H_j\|g\|/\sqrt n$.

\paragraph{Exact persistence and reverse counting.}
For a passing label the unique new probability solutions of the
active tie equations, before testing signs, are
\begin{equation}\label{ep6:rankone}
 q'=q-K_A d_A\,\frac{v^\top q}{D_A},\qquad
 p'=p-K_B^\top v\,\frac{d_B^\top p}{D_B}.
\end{equation}
Indeed the corrections are contrasts. Substitution gives the
new ties, and nonzero denominators imply invertible updated
contrasts by the rank-one determinant identity. In particular
\begin{equation}\label{ep6:reverse}
 v^\top q'=(v^\top q)/D_A,\qquad
 d_B^\top p'=(d_B^\top p)/D_B.
\end{equation}
On the common event, \eqref{ep6:pins} gives
$|v^\top y|\le2\omega/\sqrt n$ and
$|d_B^\top x|\le2s\omega$.
The changes of the two strategies are at most
$\operatorname{poly}(n)e^{D+10u}\omega$ by the inverse bounds.
For the scores, use \eqref{ep6:reverse} in
$A'q'=Aq'+d_A v^\top q'$ and
$(B')^\top p'=B^\top p'+v d_B^\top p'$.
The same bound with another polynomial applies, including to
the ties. Since $u\le\sqrt n$ and $\omega=e^{-4D}$, all signs
persist. These are distinct exact labels of the updated game.

Since both original simplex norms are at least $1/\sqrt n$, their
ratios to the new norms are at most two for large $n$. Thus with
$x'=p'/\|p'\|$, $y'=q'/\|q'\|$, the reverse tests are
\begin{equation}\label{ep6:backtest}
 |v^\top y'|\le 4\omega e^{10u}/\sqrt n,\qquad
 |(-d_B)^\top x'|\le 4s\omega e^{10u}.
\end{equation}
Given $G'_1,G'_2$, the direction $v$ is still uniform. For any
one of their equilibrium labels the probability of the first test
is at most $C\omega e^{10u}$ by the spherical coordinate density.
Given also $v$, the scalar in the second test has Gaussian variance
$s^2$ by the reverse form of \eqref{ep6:step}. Hence the conditional
expected number passing the reverse tests is at most
$C Q'\omega^2 e^{20u}$, where $Q'=e^{F'}$. Markov bounds the
number by $C Q'\omega^2 e^{21u}$ except with probability $e^{-u}$.
Comparison with half the lower bound in \eqref{ep6:many} cancels $\omega^2$.
We obtain $F-F'\le22u+O(1)$ on this event. Apply
exchangeability to the other direction. Including the exceptional
probability of Theorem~\ref{ep6:margin}, with $\kappa=9\eta$, gives
\[
 \Pr\{|F-F'|>22u+C\}
 \le C'\{\exp(-c u^{\theta_1/2})+\exp(-c n^\kappa)\}.
\]
For larger thresholds use the bound at $u=\sqrt n$ and
$|F-F'|\le C_\gamma n$. This yields \eqref{ep6:tail} with
$\theta_0=\min(\theta_1/4,\kappa)$, decreasing constants if needed.

\subsection{From one update to the full count}
In any fixed orthonormal basis $v_1,\ldots,v_n$ the pairs
$(G_1v_i,G_2v_i)$ are independent. Apply the variance bound
by resampling one independent variable at a time and average over
a random Haar basis. Each direction has the law of $v$.
Thus for any square-integrable function $Z$ of the inputs,
with $Z'$ its updated version,
\begin{equation}\label{ep6:gap}
 \operatorname{Var} Z\le \frac n{2(1-t)}
          \mathbb E (Z-Z')^2 .
\end{equation}
Indeed at $t=0$ this is the independent replacement argument.
For general $t$ use the conditional Gaussian Hermite expansion
in each replacement variable. A nonconstant component of degree
$j$ has its squared norm multiplied by $1-t^j\ge1-t$ in half the
expected squared difference.

For reference, writing $W=F-\mathbb EF$, we have for
$p=2,4,8,\ldots$ at $t=0$
\begin{equation}\label{ep6:mom}
 \|W\|_p\le C p\sqrt n\,\|F-F'\|_p .
\end{equation}
For $p=2$ this follows immediately. For $p\ge4$ apply
\eqref{ep6:gap} to $|W|^{p/2}$. By the mean value bound,
exchangeability and H\"older,
\[
 \|W\|_p^p\le \|W\|_{p/2}^p+
 C_0 n p^2 \|F-F'\|_p^2\|W\|_p^{p-2}.
\]
Divide by $\|W\|_p^{p-2}$ when nonzero and sum the resulting
squared bounds over dyadic exponents. This proves \eqref{ep6:mom}.

Integrating \eqref{ep6:tail} and using \eqref{ep6:mom} gives, for
all real $p\ge2$ by rounding up to a dyadic power,
\[
 \|F'-F\|_p\le C p^{1/\theta_0},\qquad
 \|F-\mathbb E F\|_p\le C\sqrt n\,p^{1+1/\theta_0}.
\]
Consequently for $z\ge1$, by Markov with $p$ a sufficiently
small constant times $z^{\theta_0/(1+\theta_0)}$ for large $z$,
\begin{equation}\label{ep6:fulltail}
 \Pr\{|F-\mathbb E F|>z\sqrt n\}
 \le C\exp\big(-c z^{\theta_0/(1+\theta_0)}\big).
\end{equation}
No negative power of $1-|r|$ occurs in these estimates.

Finally the deterministic difference between $F/n$ and $L_n(r)$
lies in $[0,\gamma+(\log 2)/n]$. For a fixed positive tolerance
choose the floor parameter less than a quarter of that tolerance.
This yields the uniform probability and moment assertions about
the unfloored count, including almost sure concentration along
any deterministic sequence $r_n\in[-1,1]$ under any coupling
by Borel--Cantelli. Let $a_n(r)\ge b_*$ and take $\gamma=b_*/4$.
Then $\mathbb EF\ge n a_n(r)\ge4\gamma n$, and $\log N_n(r)\ge 2\gamma n$ except with probability
bounded by \eqref{ep6:fulltail} at $z=\gamma\sqrt n$.
Off the exception the log discrepancy is at most $e^{-\gamma n}$,
and on it at most $\gamma n+\log2$, so $\|F-\log N_n(r)\|_p=O(1)$.
This proves the remaining $L^p$ bounds in
Theorem~\ref{ep6:concentration}.
\section{An exponential upper tail under a tilted law}\label{ep6:entropy}

We now use the one-projection update at $t=0$ under a change of
measure. This supplies the exponential upper tail needed for
comparisons between nearby dimensions, including at $r=1$.

\begin{theorem}\label{ep6:exp}
Fix $\gamma>0$ and put $Q=e^{\gamma n}+N_n(r)$, $F=\log Q$.
There are $C<\infty$ and $\tau_0>0$ such that for all
$0<\tau\le\tau_0$ uniformly in $n$ and $-1\le r\le1$,
\begin{equation}\label{ep6:entropybd}
 \operatorname{Ent}(Q^\tau)\le C n\tau^2\mathbb E Q^\tau,\qquad
 0\le\frac{\log\mathbb E Q^\tau}{n\tau}
       -\frac{\mathbb EF}{n}\le C\tau .
\end{equation}
Consequently for each fixed $h>0$ there is $c_h>0$ such that
\[
 \sup_{-1\le r\le1}\Pr\{L_n(r)>a_n(r)+h\}\le C_h e^{-c_h n}.
\]
Also
$\lim_{\tau\downarrow0}\sup_{n,r}
 |(n\tau)^{-1}\log\mathbb E N_n(r)^\tau-a_n(r)|=0$.
\end{theorem}

The second inequality in \eqref{ep6:entropybd}, which the proof
below derives from the first by Herbst's argument, is equivalent to
the bound $\log\mathbb E e^{\tau(F-\mathbb EF)}\le Cn\tau^2$
for $0<\tau\le\tau_0$. Exponential Markov then gives
$\Pr\{F-\mathbb EF\ge z\}\le\exp(-\min\{z^2/(4Cn),\tau_0z/2\})$
for $z>0$. This is the form in which later sections use the upper
tail from \eqref{ep6:entropybd}.

\subsection{Margins under an upward tilt}\label{ep6:tilted}

Use $\mathbb P_\tau$ with density $Q^\tau/\mathbb E Q^\tau$
on the original game. All auxiliary choices given the game
retain their original laws. We need only that a fixed fraction
of labels have good margins if $Q>2e^{\gamma n}$. It would not
suffice to multiply a stretched-exponential failure probability
by the largest possible tilt at fixed $\tau$.

Take $\delta$ and the geometry of the projection proof.
Use Theorem~\ref{ep6:margin} with a sufficiently small $\eta$ and
set $D=n^{1-\eta}$, $b=n^{-8\eta}$. We claim that uniformly for
$0\le\tau\le\tau_0$ and all $r$, except on a set of
$\mathbb P_\tau$ probability $O(e^{-n^\zeta})$ for some $\zeta>0$,
the following bound holds.
\begin{equation}\label{ep6:goodtilt}
 Q>2e^{\gamma n}\quad\Longrightarrow\quad
 \#\{\text{good labels in the projection proof}\}\ge Q/3 .
\end{equation}
We may include all unconditioned geometric estimates with
failure $O(e^{-c n})$ from the margin and projection proofs on
the same event, by decreasing $\tau_0$ since $Q\le e^{C_\gamma n}$
and the normalizer is at least one. This includes crude upper
bounds on the numbers of small unused margins per label, as
proved by a union bound over the independent exterior tests.
Throughout the proof all rectangular games use the original $n$
in scales and floor.

For $0\le\tau\le n^{-1+90\eta}$, apply the margin theorem at
$12\eta$, allowed by taking $\eta$ sufficiently small. Its threshold
$e^{-n^{1-12\eta}}$ is larger than $e^{-D}$. The proof there
gives failure $e^{-\Omega(n^{108\eta})}$ from coverage and the
small-value and deletion estimates, with still smaller errors
in the boundary layers. This dominates the density bound
$e^{C_\gamma n^{90\eta}}$ and proves \eqref{ep6:goodtilt} here.

For $n^{-1+90\eta}\le\tau\le\tau_0\le1$, first work in a fixed
rectangle after $O(1/b)$ deletions, writing $Q_R$ for its
floored count. Use eligibility at threshold $e^{-bn/2}$.
The boundary layers will require a larger threshold for eligibility
and a corresponding larger deletion budget.
Let $B_R$ count eligible large labels with a bad interior margin
below $e^{-D}$ on the $q,C_A$ side. For the moment consider
the interior-noise case $\sigma\ge e^{-bn/4}$.

Claim~\ref{mg:forward}, applied on a game satisfying the
unconditioned geometric estimates to the collection of the $B_R$
labels (here $D_*=D$), gives the following statement. When
$B_R\ge e^{3\gamma n/4}$, with conditional probability at least
$1-e^{-\Omega(n^{9\eta})}\ge1/2$ the updated list has at least
$e^{-D/50} B_R$ labels which were covered and bad in the original
rectangle. This uses just the random choice of rows, the projected
small-value estimate and the norm bound, and the auxiliary choices
keep their law under $\mathbb P_\tau$. In particular it uses no
comparison of $Q_R$ with the updated denominator. Write $B_*$ for
the number of updated labels qualifying in this way, requiring the
original geometry. By Claim~\ref{mg:reverse}, which holds in the
untilted joint law, summed over the updated large labels with
the amplitude $s=e^{-bn}$ of Section~\ref{sec:margin6} and $bn=o(D)$,
\[
 \mathbb E[B_*\mid\text{updated game, row set}]
 \le e^{-3D/4} Q'_R
\]
for large $n$. Hence by conditional Jensen,
$\mathbb E B_*^\tau\le e^{-3\tau D/4}\mathbb E Q_R^\tau$,
since the two marginal laws agree. Using the forward lower bound
and treating small lists and geometric exceptions separately gives
\begin{align}
 \mathbb E B_R^\tau
 &\le 2 e^{\tau D/50}\mathbb E B_*^\tau
      +e^{3\tau\gamma n/4}+ O(e^{-c n})\nonumber\\
 &\le e^{-\tau D/2}\mathbb E Q_R^\tau . \label{ep6:badtilt}
\end{align}
Here $Q_R^\tau\ge e^{\tau\gamma n}$, $\tau D\ge n^{89\eta}$ and
$\tau_0$ was chosen small for the geometric exception. The other
side uses the transposed move.

In a boundary layer use the coupled move of Section~\ref{sec:margin6}, at $\eta_1=10\eta$ with
$b_0=n^{-80\eta}$ and eligibility threshold $e^{-b_0n/2}$.
Use rectangles with $O(1/b_0)$ deletions. By
Claim~\ref{mg:forward} its forward loss in the log is
$O(n^{1-\eta_1})=o(D)$, and by Claim~\ref{mg:reverse} the reverse
upper bound is $n^{O(1)}e^{-D+b_0n}\le e^{-3D/4}$. Thus
\eqref{ep6:badtilt} holds in this case as well.

For either choice of threshold, every large label can be made
eligible by deleting its unused actions below that threshold.
The deletion budget holds outside an exception of probability
$O(e^{-cn})$ by the independent exterior tests. We compare
moments before summing over rectangles. If $j$ actions are removed,
\begin{equation}\label{ep6:rectmom}
 \mathbb E Q_R^\tau\le C^j\mathbb E Q^\tau .
\end{equation}
Indeed add one fresh action. On good operator norms in the smaller
game, each large label survives with conditional probability at
least $c>0$ by the bounded unit tie. With the floor retained,
the surviving mass including the floor is at most the old mass
and its conditional mean is at least a fixed positive fraction of
it, since small labels are negligible. Raising to $\tau\le1$
retains at least that fraction in conditional expectation. The
bad norm events cost $O(e^{-cn})$ in the moment by the choice of
$\tau_0$, absorbed in a fixed factor per step. Iterate to prove
\eqref{ep6:rectmom}.

By \eqref{ep6:badtilt}, \eqref{ep6:rectmom} and subadditivity of
the $\tau$ power, the expected $\tau$ power of the number of
large labels with any bad interior margin is at most
\[
 \left\{\exp\big(O(n^{80\eta}\log n)-\tau D/2\big)
               +O(e^{-cn})\right\}\mathbb E Q^\tau .
\]
For exterior margins below $e^{-D}$ delete the corresponding
single action. Given its smaller game the expected number of
hits is at most $C\sqrt n e^{-D}$ times the smaller count.
Conditional Jensen and \eqref{ep6:rectmom} give the same bound
after summing over the $2n$ choices. Since $\tau D\ge n^{89\eta}$,
the total bad count exceeds $Q/10$ with probability
$O(e^{-n^\zeta})$ under $\mathbb P_\tau$ for some $\zeta>0$,
by bounding $Q^\tau$ there by $10^\tau$ times the bad count to
power $\tau$. This proves \eqref{ep6:goodtilt}.

\subsection{One-sided increments and entropy}

Use \eqref{ep6:step} with $t=0$. We claim
\begin{equation}\label{ep6:tiltstep}
 \mathbb E_\tau[(F-F')_+^2]\le C_\gamma
 \qquad(0\le\tau\le\tau_0).
\end{equation}
On the original games of \eqref{ep6:goodtilt} with
$Q>2e^{\gamma n}$, the forward part of the proof of
\eqref{ep6:tail} holds \emph{conditionally} with failure
$O(\exp(-c u^{\theta_1/2}))$ for $u_0\le u\le\sqrt n$.
In particular at least $c Q\omega^2 e^{-u}$ labels in the new
game pass \eqref{ep6:backtest}. Let $R_u$ count all labels of
the new game passing those reverse tests. In the original untilted
joint law,
$\mathbb E[R_u\mid G'_1,G'_2]\le C Q'\omega^2e^{20u}$.
On the forward success event write $d=F-F'$. For $d\ge 30u$
and $\tau_0\le1/4$ we have
\[
 Q^\tau=(Q')^\tau e^{\tau d}
 \le C (Q')^\tau\,\frac{R_u}{Q'\omega^2}
              \exp\big(u-(1-\tau)30u\big).
\]
Integrate with the untilted joint law, conditioning the right side
on the updated game. Dividing by $\mathbb E Q^\tau=\mathbb E(Q')^\tau$
bounds this tilted probability by $Ce^{-3u/2}$. When $Q$ is at most
twice the floor we already have $d\le\log2$. Including the forward
and geometric exceptions, integrating the tail through $\sqrt n$
and then using the deterministic $O(n)$ bound proves
\eqref{ep6:tiltstep}.

\begin{proof}[Proof of Theorem~\ref{ep6:exp}]
Use $\operatorname{Ent}(W)=\mathbb E(W\log W)-\mathbb EW\log\mathbb EW$.
As in \eqref{ep6:gap}, work first with a fixed orthonormal basis
of input columns, conditioning on all column pairs but one.
Entropy tensorizes, so the total entropy is bounded above by
the sum of the expected one-coordinate entropies. This follows by
iterating the conditional entropy identity and Jensen for the convex
entropy functional, whose convexity follows from joint convexity
of $(x,y)\mapsto x\log(x/y)$. For one coordinate, with $W'$ its
conditionally independent replacement, the expected conditional
entropy is at most
$\frac12\mathbb E[(W-W')(\log W-\log W')]$ by Jensen for the log.
Apply this to $W=Q^\tau$, average the basis as before and use
exchangeability. Since $1-e^{-x}\le x$ for $x\ge0$, this yields
\[
 \operatorname{Ent}(Q^\tau)
 \le n\mathbb E[(Q^\tau-(Q')^\tau)\tau(F-F')\mathbf1_{\{F>F'\}}]
 \le n\tau^2\mathbb E[Q^\tau(F-F')_+^2].
\]
Apply \eqref{ep6:tiltstep} for the first inequality in
\eqref{ep6:entropybd}. The derivative of
$\tau^{-1}\log\mathbb E Q^\tau$ is
$\operatorname{Ent}(Q^\tau)/(\tau^2\mathbb E Q^\tau)$, and its
value at zero by continuity is $\mathbb EF$. Integrate the bound.
The preceding steps use $n$ above a cutoff depending on $\gamma$.
For the finitely many smaller $n$, $F$ takes values in an interval
of length at most $C_\gamma n$, so the entropy form of Hoeffding's
lemma gives $\operatorname{Ent}(Q^\tau)\le\tfrac18 C_\gamma^2n^2\tau^2
\,\mathbb EQ^\tau$, which is absorbed in the constant.

For the upper tail take $\gamma<h/4$ and $n$ sufficiently large,
then use exponential Markov with a fixed $\tau>0$ sufficiently
small in terms of $C$ and $h$. For the last assertion use
$\mathbb E N_n^\tau\le\mathbb E Q^\tau$ and
$\mathbb E F/n-a_n(r)\le\gamma+(\log2)/n$.
Take $n$ above a fixed sufficiently large cutoff, then send
$\tau$ to zero and $\gamma$ to zero. For the finitely many
smaller dimensions use the deterministic bounded range of the
log and Taylor's formula uniformly over $r$. Jensen gives the
other direction.
\end{proof}

\begin{corollary}\label{ep6:tau}
For each $b_*>0$, uniformly on all $(n,r)$ with
$a_n(r)\ge b_*$ and $0<\tau\le\tau_0(b_*)$,
\[
 0\le (n\tau)^{-1}\log\mathbb E N_n(r)^\tau-a_n(r)
    \le C_{b_*}\tau .
\]
\end{corollary}
\begin{proof}
Fix $\gamma=b_*/4$.
Since $\mathbb EF\ge na_n(r)\ge4\gamma n$, the last step in the proof
of Theorem~\ref{ep6:concentration} gives $0\le F-\log N_n(r)\le
e^{-\gamma n}$ outside an event of probability at most
$C\exp(-c n^{\theta_0/(2(1+\theta_0))})$, on which
$0\le F-\log N_n(r)\le\gamma n+\log2$. Hence, uniformly,
$\mathbb EF/n-a_n(r)\le Cn^{-2}$ and
$\operatorname{Var}(\log N_n(r))\le
2\mathbb E(F-\mathbb EF)^2+2\mathbb E(F-\log N_n(r))^2\le Cn$. For $\tau\ge n^{-2}$
the claim now follows from \eqref{ep6:entropybd}.
For $\tau<n^{-2}$ the variable
$Z=\tau(\log N_n-\mathbb E\log N_n)$ is bounded by $\log4$ in
absolute value, so $\log\mathbb E e^Z\le C\mathbb E Z^2\le C'n\tau^2$.
\end{proof}
\section{Support sizes, dimensions and nearby correlations}\label{s6:sec}

For the quantitative bounds let $K\subset[-1,1]$ be a compact set satisfying
\begin{equation}\label{eq:lower}
 \liminf_{n\to\infty}\inf_{r\in K}a_n(r)>0 .
\end{equation}
Only the estimates bearing a subscript $K$ or restricted to $K$
require \eqref{eq:lower}. All qualitative comparisons on the full
interval hold without it. Finitely many small dimensions can be
absorbed into constants by boundedness. Write $P_{n,r}$
for the game law and $N_{n,k}$ for its count at common support size $k$.

\paragraph{Tails and changes of law.}
For some $c,C,\nu_K>0$ depending only on $K$, for $r\in K$ and $u>0$,
\begin{equation}\label{s6:tails}
 \Pr\{L_n-a_n\ge u\}\le C e^{-c n u^2},\qquad
 \Pr\{a_n-L_n\ge u\}\le C e^{-c(\sqrt n\,u)^{\nu_K}}.
\end{equation}
For any law $\mu$ of finite relative entropy
$H=D_{\rm KL}(\mu\Vert P_{n,r})$,
\begin{equation}\label{s6:change}
 \mathbb E_\mu L_n\le a_n+C_K\sqrt{H/n}.
\end{equation}
Indeed Corollary~\ref{ep6:tau} gives
$\log\mathbb E\exp(\tau n(L_n-a_n))\le C_K n\tau^2$
for all $\tau\ge0$, enlarging the constant for $\tau\ge\tau_0$
by $0\le L_n\le\log4$. Optimize exponential Markov for the upper
tail. Jensen under $\mu$ applied to the exponential divided by the
density gives $\mathbb E_\mu L_n-a_n\le C_K\tau+H/(n\tau)$,
proving \eqref{s6:change} by optimization. For the lower tail take
$\gamma>0$ with $a_n\ge 8\gamma$ uniformly for large $n$ by
\eqref{eq:lower}. On $L_n<2\gamma$, the floored
log $F$ falls below its mean by at least $\gamma n$.
Otherwise $F-nL_n\le e^{-\gamma n}$ and $\mathbb EF\ge n a_n$.
Use \eqref{ep6:fulltail} on both events, with $u\le\log4$ and
$\sqrt n\,u\ge1$ since other cases are immediate after changing
constants. This gives the second bound.

\paragraph{Deterministic support weights (sketch).}
The floored estimates of Theorems~\ref{ep6:margin},
\ref{ep6:concentration} and \ref{ep6:exp} hold also for
$Q=e^{\gamma n}+\sum_{\ell}w_\ell$ with deterministic
$0\le w_{I,J}\le1$ summed over equilibrium labels. In the margin
bound use the same weights on bad labels. Indeed retain original
indices and weights in all subgames. Small supports still have
negligible mass and every surviving label keeps its weight.
Coverage uses Markov on the missed weight. Multiply each projected
test by its label weight, as allowed in the small-value bounds.
All reverse conditional expectations are linear sums over the
updated list with these fixed weights, and the moment comparisons
under the tilt apply to the weighted denominator itself.
No separation estimate changes.

Granting these weighted versions, uniformly for $r\in K$,
\begin{equation}\label{s6:bands}
 \left|a_n(r)-\max_{1\le k\le n}
            n^{-1}\mathbb E\log(1+N_{n,k})\right|
 \le C_K\sqrt{\log(2n)/n}.
\end{equation}
Take the preceding $\gamma$ and $F_k=\log(e^{\gamma n}+N_{n,k})$.
The weighted version of \eqref{ep6:entropybd} implies
$\Pr(F_k-\mathbb EF_k\ge z)\le C e^{-c z^2/n}$ for $z>0$
by the same bounded-range argument. Since
$\log N_n\le\log n+\max_k F_k$, integrating the union bound gives
$n a_n\le\max_k\mathbb E F_k+O_K(\sqrt{n\log(2n)})$.
A maximizing $k$ therefore has $\mathbb EF_k\ge4\gamma n$
for large $n$. By \eqref{ep6:fulltail} with weights,
$F_k<3\gamma n$ has probability smaller than every inverse power.
Off this event replacing its floor by one costs $O(e^{-\gamma n})$.
This proves one side, and $1+N_{n,k}\le2 N_n$ gives the other.

\begin{proposition}[Dimension comparison]\label{s6:dim}
For $1\le m\le n$ and $r\in K$,
\[
 -C_K\frac{n-m}{n}\le a_n(r)-a_m(r)
               \le C_K\sqrt{\frac{n-m}{n}} .
\]
Moreover $\sup_{-1\le r\le1}|a_n(r)-a_m(r)|\to0$ whenever
$m/n\to1$ and $n\to\infty$.
\end{proposition}
\begin{proof}
Fix $\gamma>0$ and use the common floor in
$U_l=\log(e^{\gamma n}+N_l(r))$, $l=m,n$. Write $j=n-m\ge1$.
Take $\delta$ small enough that sizes $k>(1-\delta)n$ contribute
at most $e^{\gamma n/4}$ for large $n$. We may take
$j\le\delta n/2$ since larger $j$ are trivial for the quantitative
bound. Adding one action to each player at a time, through square
games of sizes $m,m+1,\dots,n$, gives
$\mathbb E U_n\ge\mathbb E U_m-C_\gamma j$ on the full interval.
At each step let $Z$ consist of the new row of $A$ on the old
columns and the new column of $B$ on the old rows. These entries
use disjoint cells, so $Z$ is a standard Gaussian vector
independent of the smaller game, also at $r=\pm1$. An old
equilibrium survives if both new scores lie in intervals of length
one below the respective unit ties. Use the two-dimensional frames
$V_\ell=\operatorname{diag}(y_\ell,x_\ell)$ of unit equilibrium
directions. On the norm event the unit ties of large labels are at
most $C/\sqrt\delta$, so the weights are supported in a fixed
ball. The cross projection norm of two such frames is
$\max\{|y_\ell^\top y_{\ell'}|,|x_\ell^\top x_{\ell'}|\}$.
Hence Lemma~\ref{lem:sep6} with no withheld rows, applied for both
players to the current square game as a game of its own dimension
$l\ge n/2$ (with at most $e^{\gamma l/4}\le e^{\gamma n/4}$
exceptions), gives the separation hypothesis of
Corollary~\ref{lem:intermediate} with at most
$2e^{\gamma n/4}\le e^{\gamma n/3}$ exceptions per label. If the
expected number of passing labels is below $e^{2\gamma n/3}$, the
floor already makes the loss at most $Ce^{-\gamma n/3}$.
Apply \eqref{ep6:small} and integrate the positive log loss
through $\sqrt n$, using the deterministic linear bound beyond it.

For the reverse comparison Chebyshev and
Theorem~\ref{ep6:concentration} give
$U_n\ge\mathbb EU_n-C_\gamma\sqrt n$ with probability at least
$1/2$. Delete $j$ uniformly random actions of each player,
independently. Each label of size at most $(1-\delta)n$ survives
by avoiding its supports with probability at least
$(\delta/2)^{2j}$. Including the floor, the preserved mass is at
most $e^{U_n}$ and has conditional expectation at least
$(\delta/2)^{2j}e^{U_n}/2$. Thus with unconditional probability
at least $e^{-C_\gamma j}$ the smaller game satisfies
\[
 U_m\ge\mathbb EU_n-C_\gamma(\sqrt n+j).
\]
It has the ordinary $m$-game law. The upper tail from
\eqref{ep6:entropybd} applies also to $U_m$ since it is the
increasing convex $1$-Lipschitz transform
$z\mapsto\log(e^z+e^{\gamma n}-e^{\gamma m})$ of the usual
floored log at $m$. Jensen transfers the centered upper tail.
Consequently $\mathbb E U_n-\mathbb E U_m\le C_\gamma\sqrt{nj}$.

For $r\in K$ choose $\gamma$ as in \eqref{s6:tails}. Since
$m\ge n/2$, those lower tails give
$\mathbb E U_l=l a_l+O_K(1)$ for $l=m,n$ by splitting at
$\log N_l=3\gamma l$. Divide by $n$, absorbing the divisor change
using boundedness. For arbitrary $r$ instead use the floor cost
at most $\gamma n+\log 2$, first send $j/n$ to zero and then
$\gamma$ to zero.
\end{proof}

\paragraph{A thin interval around any correlation.}
Couple the games by the same $X,Y$, and let $\mathcal E(r)$ be
the set of equilibrium support labels. For fixed $\gamma>0$
and sufficiently small fixed $\eta>0$, put $D=n^{1-\eta}$.
Uniformly for deterministic $r,r'\in[-1,1]$ with
$|r-r'|\le e^{-12D}$, except with probability $O(e^{-n^\zeta})$
for some $\zeta>0$,
\begin{equation}\label{s6:thin}
 |\mathcal E(r)\mathbin{\triangle}\mathcal E(r')|
 \le e^{-D/10}\big(e^{\gamma n}+N_n(r)\big).
\end{equation}
Indeed $\|B(r)-B(r')\|\le e^{-5D}$ on the usual norm event
since $|\sqrt{1-r^2}-\sqrt{1-(r')^2}|\le\sqrt{2|r-r'|}$.
Use Theorem~\ref{ep6:margin} at both parameters, with support
cutoff so small that excluded sizes contribute at most
$e^{\gamma n/4}$. On a good label the perturbed contrast inverse
has norm at most $2e^D$ by the inverse bound. The probability
and score errors are therefore at most
$\operatorname{poly}(n)e^{-4D}$, preserving every sign.
Each directed loss is at most $2e^{-D/8}$ times its own floored
count. The two counts differ by at most the sum of the losses,
so moving the second-count contribution to the left gives
\eqref{s6:thin}. On $K$ one can remove the floor there, increasing
the right side by at most a factor two with the same type of
exception, by \eqref{s6:tails} and sufficiently small $\gamma$.

\section{Continuity through both endpoints}\label{e6:sec}

The thin interval in \eqref{s6:thin} controls actual label lists.
To compare exponential rates we can take an interval independent
of dimension. The strategies may move within their original
supports. The argument is not a map between equilibria: each equilibrium
support pair of size at least $\delta n$ stays an equilibrium of a
perturbed game with conditional probability at least
$e^{-Cn\epsilon_s}$, with $\epsilon_s$ defined below
(Proposition~\ref{e6:survive}). The covariance of the two tie systems after projection
off constants stays nonsingular even at identical payoffs and at
zero sum.

\begin{theorem}\label{e6:main}
The family $\{a_n:n\ge1\}$ is equicontinuous on $[-1,1]$.
For any compact $K$ satisfying \eqref{eq:lower} and all sufficiently small $h>0$,
\begin{equation}\label{e6:mod}
 \limsup_{n\to\infty}
 \sup_{\substack{r,r'\in K\\ |r-r'|\le h}}
 |a_n(r)-a_n(r')|
 \ \le\ C_K\sqrt{\frac{\log\log(1/h)}{\log(1/h)}} .
\end{equation}
For the common-input coupling, let $\mathcal U_n$ be the
relatively open set of parameters where all support systems are
regular, as specified below. For each $b>0$,
\begin{equation}\label{e6:simul}
 \Pr\left\{\sup_{r\in\mathcal U_n}
                  (L_n(r)-a_n(r))> b\right\}
       \le C_b e^{-c_b n}.
\end{equation}
Existence of the ordinary limit on any dense subset of $(-1,1)$
implies uniform convergence of the means on the closed interval,
including convergence at $r=1$.
\end{theorem}

Here regular means that all square active contrast systems are
invertible, no active solution has a zero coordinate or an extra
tie, and the rectangular contrast systems for more replies than
support points have full column rank. These are strict conditions
on finitely many minors and solutions. They hold almost surely at
each deterministic parameter, and the count is locally constant
there. Almost surely the complement of $\mathcal U_n$ in $[-1,1]$ is
finite. Indeed with $r=\cos\phi$ each condition is the nonvanishing
of a trigonometric polynomial in $\phi$, and this polynomial is not
identically zero since it is nonzero at any fixed $\phi$ almost
surely. Equation~\eqref{e6:simul} is one-sided. We make no assertion
about a possibly infinite count exactly at random degeneracies.

\subsection{Geometry at a fixed resolution}
\begin{lemma}\label{e6:spectral}
Fix $0<\delta\le1$ and $0<\varepsilon\le\sqrt\delta/10$.
For all sufficiently large $n$, with probability at least
$1-\exp(-\varepsilon^4 n^2/4)$, simultaneously for every
$I,J$ with $|I|=|J|=k\ge\delta n$ and both $C=C_A,C_B$,
\[
 \frac{\#\{a:s_a(C)\le\varepsilon\sqrt n\}}{k-1}
       \le \frac{9\varepsilon}{\sqrt\delta}.
\]
Here singular values are counted on the contrast spaces.
The probability estimate is uniform in $-1\le r\le1$.
\end{lemma}

\begin{proof}
For a fixed pair and either marginal, orthonormal contrast bases
give a $d$ by $d$ standard Gaussian matrix $G$, $d=k-1$, by
orthogonal invariance. Put $t=\varepsilon\sqrt n$ and
$h=\lceil2t\sqrt d\rceil+1<d$ for all large $n$.
Delete $h$ columns to obtain $W$. By interlacing of the Gram
matrices, the number of singular values of $G$ at most $2t$ is
at most
\[
 h+4t^2\operatorname{tr}(W^\top W)^{-1}.
\]
Each diagonal entry of the inverse Gram matrix is the reciprocal
squared distance of its column to the span of the other columns,
by the Schur complement. Conditionally on those columns the
squared distance has law $\chi^2_{h+1}$, with reciprocal mean
$1/(h-1)$ by direct integration. Thus the expected count is at most
$h+4t^2(d-h)/(h-1)\le 4t\sqrt d+2$.

Let $\phi$ equal one up to $t$, decrease linearly to zero at
$2t$, and vanish thereafter. The sum $\sum_a\phi(s_a(G))$
majorizes the desired count and has the preceding expectation
bound. It is $\sqrt d/t$-Lipschitz in Frobenius norm by the
Hoffman--Wielandt inequality applied to the symmetric dilation
$\left(\begin{smallmatrix}0&G\\G^\top&0\end{smallmatrix}\right)$
and Cauchy--Schwarz. Indeed the trace of the product of two
symmetric matrices is the sum of the pairwise eigenvalue products
weighted by the squared overlaps of the two eigenbases. This
weight matrix is doubly stochastic, so rearrangement bounds the
trace by the dot product of the ordered eigenvalues. Expanding
the squared Frobenius distance gives the required inequality.
Gaussian concentration bounds the probability
of exceeding the mean by $t\sqrt d$ by $\exp(-t^4/2)$.
On the complementary event the fraction is at most
$6t/\sqrt d\le9\varepsilon/\sqrt\delta$ for large $n$.
A union bound over at most $2\cdot4^n$ tests proves the claim.
\end{proof}

Fix a small noise amplitude $s>0$, put $H=\log(1/s)$,
$\alpha=H^{-4}$ and $\epsilon_s=\log H/H$. Constants may depend
on the minimum support fraction $\delta>0$. Take $n$ sufficiently
large depending on $s,\delta$. Write $x,y$ for positive unit
equilibrium directions on $I,J$, respectively, with $k\ge\delta n$.
Unit slacks use these normalized directions, for example the
common row score minus $A_{iJ}y$ for $i\notin I$.

\begin{lemma}\label{e6:geo}
Off an event of probability $C_s e^{-c n}$, simultaneously over
all correlations and all such labels,
\begin{enumerate}
\item $\|X\|+\|Y\|\le C\sqrt n$, and each contrast matrix has
at most $C\sqrt\alpha\, n$ singular values below $\sqrt{\alpha n}$.
\item On each side the overlap with the normalized active constant
is at least a fixed $c>0$. At most $Cn/H$ active coordinates
on each side are below $\sqrt{s}/\sqrt n$. At most $Cn/H$
unused slacks on each side are below $\sqrt{s}$.
\end{enumerate}
The constants $c,C$ do not depend on $s$.
\end{lemma}
\begin{proof}
Use Gaussian norm tails and write $r=\cos\phi$, $0\le\phi\le\pi$.
On the norm event the matrices are $C\sqrt n$-Lipschitz in angle.
Apply Lemma~\ref{e6:spectral} at twice the threshold on a
sufficiently fine fixed mesh.

Consider one marginal score matrix $M$ in row orientation.
Write $z$ for its opposing unit direction and $t=\sqrt s$.
If $a$ specified active coordinates have magnitude below
$t/\sqrt n$, the vector is within $2t$ of a unit vector on the
remaining coordinates. Use a $t$-net there of size at most
$(C/t)^{k-a}$ and a mesh of angles with spacing $t$.
A net point has active score contrasts of norm at most
$Ct\sqrt n$. At a fixed point these are $k-1$ standard normals in
contrast coordinates, giving probability at most
$(C_\delta t)^{k-1}$ by the ball volume. For $a$ specified extra
nearly tied rows, instead use a net of size $(C/t)^k$ and project
all $k+a$ scores off the common constant. The bound now has
exponent $k+a-1$. A union over supports, specified subsets,
angles and both players costs at most $C^n C/t$ besides the nets.
Thus $a=\lceil C_0 n/H\rceil$ suffices for large $C_0$.
Repeating the coordinate argument at a fixed small $t_0$ with
$a=\lfloor\delta n/2\rfloor$ gives the overlap bound by positivity.
\end{proof}

\paragraph{The determinant of an original label.}
For comparison only, the next corollary applies at any fixed
correlation; no later proof uses it.
Together with Theorem~\ref{ep6:margin} it controls the determinant
on all but a vanishing relative mass of large labels. The
conditional determinant bound needed for a new game is separate.
\begin{corollary}\label{e6:logdet}
For fixed $\delta>0$, $1\le D=o(n)$ and some $c>0$, with probability
at least $1-e^{-cn}$ the following estimate holds simultaneously for
both matrices and every pair of supports in Lemma~\ref{e6:spectral}
whose corresponding least contrast singular value is at least
$e^{-D}$. With $d=k-1$,
\[
 \log|\det(C/\sqrt n)|
   =\frac d2\big(\log(d/n)-1\big)
       +O_\delta\big(n^{7/8}\log n+\sqrt{nD}\big).
\]
The determinant uses orthonormal contrast bases.
\end{corollary}

\begin{proof}
Write the singular values of a fixed $G$ in increasing order and
set $a=n^{-1/8}$. The proof of Lemma~\ref{e6:spectral} applies with
$\varepsilon=a$, since $a^4n^2=n^{3/2}$. Hence the count below
$a\sqrt n$ is $O_\delta(n^{7/8})$ simultaneously, and its expectation
for a fixed pair obeys the same bound. The clipped logarithmic sum
\[
 H(G)=\sum_{l=1}^d\log\max\{a,s_l(G)/\sqrt n\}
\]
is $1/a$-Lipschitz. Gaussian concentration and a union bound control
all deviations from the respective means by $n^{7/8}$ except on
an event of probability $\exp(-\Omega(n^{3/2}))$.

For the mean, Gram--Schmidt gives
$\mathbb E\log|\det(G/\sqrt n)|=\frac12\sum_{j=1}^d
\mathbb E\log(\chi_j^2/n)$. For $j>2$ the expected logarithm of
$\chi_j^2$ lies between $\log(j-2)$ and $\log j$ by Jensen applied
to the reciprocal and to the variable itself. The first two means
are finite, so Stirling's formula gives the claimed main term up to
$O(\log n)$. Clipping adds the integral over $v\ge-\log a$ of the
expected count below $e^{-v}\sqrt n$. Up to $4\log n$ this costs
$O_\delta(n^{7/8}\log n)$. Beyond that point a least singular value
below $e^{-v}\sqrt n$ forces one column within $ne^{-v}$ of the
span of the others by taking a largest coordinate of a right singular
vector. The normal small-ball bound and a union over columns give
expected count at most $C n^3e^{-v}$, with negligible integral.

Finally, except with probability $e^{-\Omega(n)}$, simultaneously
for all the matrices and all $l$,
\[
 s_l(G)/\sqrt n\ \ge n^{-3}\exp(-10n/l^2).
\]
Indeed let $V$ have orthonormal columns spanning the bottom $l$
right singular space and take an $l$-row minor $V_S$ of maximal
absolute determinant. Each entry of $V V_S^{-1}$ is bounded by
one by Cramer's rule. Projecting orthogonally off the columns of
$G$ outside $S$ gives
\[
 \|\operatorname{proj} G_S\|_{\rm F}
 =\|\operatorname{proj} G V V_S^{-1}\|_{\rm F}
 \le s_l(G)\sqrt{dl}.
\]
For a fixed $S$ this projected norm is $\chi_{l^2}$ by conditioning
on the remaining columns. Failure of the displayed singular value
bound makes each of $l^2$ standard normals in an orthonormal basis
at most $n^{-3/2}\exp(-10n/l^2)$ in absolute value. The probability
is at most $e^{-10n}$ for a fixed minor. A union over at most
$2\cdot4^n 2^n$ minors suffices.

On the stated margin event the clipping error is consequently
bounded by $O_\delta(n^{7/8}\log n)$ plus
$\sum_{l\ge1}\min\{D,10n/l^2\}=O(\sqrt{nD})$ by splitting at
$\sqrt{n/D}$. This proves the estimate.
\end{proof}

\subsection{Determinants after the two tie constraints}\label{d6:sec}

\begin{lemma}\label{d6:det}
Let $k\ge\delta n$, $d=k-1$, $e=k^{-1/2}\mathbf1$, and
$P=\mathrm{Id}-ee^\top$. Use $d$-dimensional orthonormal bases for
contrast matrices $C_M=PMP$. Let $x',y'$ be unit vectors with
$e^\top x',e^\top y'\ge c>0$. For deterministic $k$ by $k$ matrices
$A,B,\mu_A,\mu_B$, put
\[
 A'=\mu_A+sH_1,\qquad
 B'=\mu_B+s(r'H_1+\sqrt{1-(r')^2}H_2),
 \qquad -1\le r'\le1 ,
\]
where $H_1,H_2$ are independent standard Gaussian matrices.
Condition on $\mathcal T=\{PA'y'=0,\ P(B')^\top x'=0\}$
by Gaussian disintegration. Put
$\alpha=(\log(1/s))^{-4}$ for sufficiently small $s>0$.
For $M=A,B$ suppose $\|C_M\|_{\rm op}\le K\sqrt n$ and
\[
 \|\mu_M-M\|_{\rm op}\le K s\sqrt n,\qquad
 \#\{i:\sigma_i(C_M)<\sqrt{\alpha n}\}\le K\sqrt\alpha\, n .
\]
Then for either $M$, uniformly in the correlation and the indicated
vectors and matrices,
\begin{align}
 \mathbb E[\log|\det C_{M'}|\mid\mathcal T]
 &\ge \sum_{i=1}^d\log\sqrt{\sigma_i(C_M)^2+\alpha^2 n}
       -\frac{C n}{\log(1/s)}
       -C\log(n/s) \nonumber\\
 &\qquad {}-2\log(1+\|C_M\|_{\rm op}/\sqrt n).
 \label{d6:bound}
\end{align}
Here $C$ depends only on $\delta,c,K$. In particular on the usual
operator norm event the error divided by $n$ vanishes as first
$n\to\infty$, then $s\downarrow0$. The same bounds add for the
logarithm of the absolute determinant product.
\end{lemma}

\begin{proof}
In the Gaussian input space, a linear combination of the two
constraints has squared norm after removing the factor $s^2$ equal to
\[
 \|u\|^2+\|v\|^2+2r'(u^\top x')(v^\top y'),\qquad u,v\perp e .
\]
This is at least $c^2(\|u\|^2+\|v\|^2)$, so disintegration is
nonsingular also at either endpoint. Regression changes each
payoff mean by a matrix in the span of $u(y')^\top$ and $x'v^\top$
as $u,v$ vary over contrasts. Every element of this span has rank
at most two, including after compression.

The conditional covariance of either contrast block lies between
$c^4s^2\mathrm{Id}$ and $s^2\mathrm{Id}$ in the Frobenius metric.
Indeed for a contrast test matrix $L=PLP$ compute the residual
variance by subtracting an arbitrary linear combination of the
constraints from the Gaussian linear form. Project both input
coefficient matrices on the left off $x'$ and on the right off $y'$.
This annihilates every subtracted term. The remaining combined
squared norm after removing $s^2$ is
$\|P_{(x')^\perp} L P_{(y')^\perp}\|_F^2\ge c^4\|L\|_F^2$,
since either projection has gain at least $c$ on $e^\perp$.
This lower covariance bound persists for unexposed orthonormal
coordinates after conditioning on the others, by the same
minimum-residual-variance characterization.

Normalize by $\sqrt n$ and write
$Z=C_{M'}/\sqrt n=D+W$ with conditional mean $D$ and centered
Gaussian $W$. Let $a_i=\sigma_i(C_M)/\sqrt n$ in decreasing order.
By the rank-two perturbation inequality and the norm hypothesis,
$\sigma_i(D)\ge a_{i+2}-Ks$ for $i\le d-2$.
Multiply $Z$ on the left by a deterministic orthogonal change
to the ordered left singular basis of $D$.
Write $m=\#\{i:a_i<\sqrt\alpha\}+2$ and $l=d-m$,
taking $s$ sufficiently small and $n$ large that $l\ge1$.
The first $l$ rows of the transformed mean have singular values
$\sigma_i(D)$, $1\le i\le l$. With probability at least $1-e^{-c_1 n}$
one has $\|W\|_{\rm op}\le C_1s$ by $1/4$-nets and the upper
covariance bound. On that event the log volume $V$ of the first
$l$ rows of $Z$ satisfies
\[
 V\ge \sum_{i=3}^{l+2}\log\sqrt{a_i^2+\alpha^2}
              - C_2 n(s/\sqrt\alpha+\alpha),
\]
by singular-value perturbation of the rectangular block and
$a_i\ge\sqrt\alpha$ in the sum.

Here are details controlling the complement and the remaining
rows. Reveal rows in order and denote by $R_j$ the distance from
the current row to its predecessors when the complementary
dimension is $j$. Given the earlier rows, the projected Gaussian
has covariance at least $c^4s^2\mathrm{Id}/n$. Its maximum density
times a ball volume gives
\[
 \Pr\{R_j\le z s\sqrt{j/n}\mid\text{earlier rows}\}
 \le (C_3 z)^j,\qquad z>0 .
\]
Consequently $\mathbb E\log R_j\ge\log(s\sqrt{j/n})-C_4$ and
$\|(\log R_j)_-\|_2\le C_4\log(n/s)$. Gram--Schmidt gives
$\|V_-\|_2\le C_4 n\log(n/s)$.
In passing the displayed bound on $V$ to expectation, one may
first truncate its target summands from above at
$\log(1+\|C_M\|_{\rm op}/\sqrt n)$, already an upper bound.
The exceptional cost by Cauchy--Schwarz is at most
\[
 C_5 n e^{-c_1 n/2}\big[\log(n/s)+
                \log(1+\|C_M\|_{\rm op}/\sqrt n)\big].
\]
For the last $m$ rows the total expected log distance is at least
\[
 m\log s+\tfrac12\log(m!/n^m)-C_4m
 \ge -m\{\log(1/s)+\tfrac12\log(n/m)+C_6\}.
\]
The corresponding omitted bottom target summands are nonpositive.
The two omitted top summands cost at most
$2\log(1+\|C_M\|_{\rm op}/\sqrt n)$.
Since $m\le K\sqrt\alpha\,n+2$, the loss from the last rows is
$O(n/\log(1/s)+\log(n/s))$. Restoring the $d\log\sqrt n$
normalization proves the assertion.
\end{proof}

\subsection{Moving both strategies within a label}

\begin{proposition}\label{e6:survive}
Fix inputs satisfying Lemma~\ref{e6:geo} and take $|r-r'|\le s^4$.
With $t=\sqrt{1-s^2}$ and independent fresh standard Gaussian
matrices $U,V$, form
\[
 A'=tX+sU,\qquad B'=tB(r')+s(r'U+\sqrt{1-(r')^2}\,V).
\]
For each old label of size at least $\delta n$ at $r$, the
conditional probability that the same supports are an equilibrium
of the updated game is at least $\exp(-C n\epsilon_s)$.
This holds uniformly for fixed small $s$ and all sufficiently
large $n$. All new probabilities and unused slacks must be positive.
\end{proposition}
\begin{proof}
Use score matrices $M_1=A$, $M_2=B(r)^\top$ and write $\mu_i$
for the corresponding means in the updated game. We have
$\|\mu_i-M_i\|\le C s^2\sqrt n$ by the square root bound.
Set $z_1=y$, $z_2=x$. Suppress restrictions to the active square
when taking contrasts. On each side put $C_i=PM_iP$, and use
the affine chart
\[
 z_i'=z_i+w_i,\qquad w_i\perp e,\qquad e=k^{-1/2}\mathbf1 .
\]
The sum is fixed and positive, so these charts give exactly the
strategies on the given supports after normalization by their sums.

\paragraph{The density formula.}
Put $a_i=\|z_i'\|$, $u_i=z_i'/a_i$, and $b_i=P\mu_i z_i'$.
The contrast residuals of the two new score matrices at these
directions have means $b_i$ and covariance $s^2$ times
\[
 \begin{pmatrix}a_1I&0\\0&a_2I\end{pmatrix}
 R
 \begin{pmatrix}a_1I&0\\0&a_2I\end{pmatrix},\qquad
 R=\begin{pmatrix}
 I&r'(Pu_2)(Pu_1)^\top\\
 r'(Pu_1)(Pu_2)^\top&I
 \end{pmatrix}.
\]
We will have $1/2\le a_i\le2$ and $e^\top u_i\ge c$.
Thus $R\succeq c^2 I$, $\det R\le1$, and the correction from
$R^{-1}-I$ in the density exponent is at most
$C s^{-2}\sum_i |u_{3-i}^\top b_i|^2$ in absolute value.
Indeed with $E=R-I$ use $R^{-1}-I=-E+ER^{-1}E$.

Write $p_w(0)$ for the density at zero of these contrasts.
On integrating over an open bounded part of the chart where
$z_i'>0$, the probability of an equilibrium there equals
\begin{equation}\label{e6:rice}
 \int p_w(0)\,\mathbb E\left[
 |\det C_{A'}\det C_{B'}|\prod_{\rm unused}\Phi(T_l)
                  \ \middle|\ \mathcal T_w\right]\,dw_1\,dw_2 .
\end{equation}
Here $\mathcal T_w$ sets both contrasts to zero. This is a
Kac--Rice formula for the affine Gaussian contrast map
\cite{azaiswschebor}; we verify it directly. Given the
active matrices the unused tests are independent, with $T_l$
equal to the realized active tie minus the corresponding unused
mean score, divided by $sa_i$. They involve disjoint fresh cells
even at either endpoint. To verify the formula approximate
a delta mass on the contrasts by a normalized small ball. For
each realization the affine contrast map has absolute Jacobian
$|\det C_{A'}\det C_{B'}|$ and a unique zero almost surely. Change
of variables bounds the weighted integral by one. In this
approximation use the active score average as the tie. On compact
regions of nonsingular covariance, Gaussian conditioning gives
continuity in the pinned residual and bounded determinant moments
at fixed dimension. Integrating first in the Gaussian matrices
therefore gives the right side in the limit. Without the exterior
factors this also bounds the probability of a zero in an open set
by the integral there, by Fatou. Thus a null boundary carries
zero probability by shrinking open neighborhoods. Change of
variables and dominated convergence give the claimed equality
for the regions below.

\paragraph{A region of sufficient volume.}
For each side take a centered Gaussian $v_i$ on the contrast space
with covariance $s^2 D_i^{-1}$, independently, where
$D_i=C_i^\top C_i+\alpha^2 nI$. Let $E_i$ be the set of old
coordinates below $\sqrt{s/n}$. Add a deterministic contrast $d_i$
equal to $s/\sqrt n$ on $E_i$, with the constant negative
compensation on its complement. Thus $\|d_i\|\le Cs/\sqrt H$.
Use $w_i=d_i+v_i$. Impose the following symmetric slabs on $v_i$.
\begin{enumerate}
\item Require $|(v_i)_j|<s/(2\sqrt n)$ on $E_i$ and
$|(v_i)_j|<\sqrt{s/n}/2$ elsewhere.
\item On each unused row $l$ of $M_i$, require
$|(M_i v_i)_l|<s$ if its old unit slack is below $\sqrt{s}$,
and $|(M_i v_i)_l|<\sqrt s/4$ otherwise.
\item Require $|z_{3-i}^\top C_i v_i|<s$ and
$|e^\top M_i v_i|<s$ on the active square.
Also impose $|\langle C_i v_i,P\mu_i(z_i+d_i)\rangle|
<s\|P\mu_i(z_i+d_i)\|$ when the vector on the right is nonzero.
\end{enumerate}
Each coordinate has standard deviation at most $s/(\alpha\sqrt n)$,
and each row test including the constant combination has standard
deviation at most $Cs/\alpha$. Unit projections of $C_i v_i$
have standard deviation at most $s$. The probability of all these
slabs is at least $\exp(-Cn\epsilon_s)$. Indeed the centered
Gaussian slab inequality \cite{sidak} bounds it below by the product of
individual probabilities. To recall the proof, conditional on
a standard normal coordinate the probability of a symmetric convex
set is even and log concave by marginalization of a log concave function \cite{prekopa}. It decreases in the absolute coordinate, hence conditioning
on a centered interval can only increase it. Rotate and iterate,
also for a singular Gaussian represented on its support.
Only $O(n/H+1)$ intervals can cost a factor as small as $c\alpha$.
The others cost at most $C\exp(-c\alpha^2/s)$ each in negative log.
In addition require
\[
 \|v_i\|<3s/\alpha,\qquad \|C_i v_i\|<3s\sqrt n .
\]
Their failure probability is at most $C e^{-c n}$ by the Gaussian
length bound, so the lower estimate persists for small $s$.
Call the resulting region $\mathcal V$. It gives strictly positive
directions, with $|a_i-1|\le Cs/\alpha$ and constant overlap
bounded below. Its boundary has measure zero.

\paragraph{The active density and its normalization.}
On $\mathcal V$ write
\[
 b_i=C_i v_i+g_i+P(\mu_i-M_i)v_i,\qquad
 g_i=P\mu_i(z_i+d_i),\quad
 \|g_i\|\le C s\sqrt{n/H}.
\]
This uses the old ties. The last slab bounds the cross product
with $g_i$. Squaring gives, for large $n$ at fixed $s$,
\[
 a_i^{-2}\|b_i\|^2
 \le \|C_i v_i\|^2+C s^2 n/H,\qquad
 |u_{3-i}^\top b_i|\le Cs\sqrt{n/H}.
\]
Indeed the remaining perturbation has norm at most
$Cs^3\sqrt n/\alpha$, and $\|u_i-z_i\|\le Cs/\alpha$.
The cross projection uses the third set of slabs.
For $d=k-1$, the prefactor $(a_1a_2)^{-d}$ costs at most
$Cns/\alpha=O(n/H)$ in the negative log. We obtain
\[
 p_w(0)\ge (2\pi s^2)^{-d}\exp\left(
   -\sum_i v_i^\top D_i v_i/(2s^2)-Cn/H\right).
\]
By Lemma~\ref{d6:det}, applied with unit inputs $u_2,u_1$, the
conditional expected logarithm of the product of the two absolute
determinants is at least
$\tfrac12\sum_i\log\det D_i-Cn/H$. We have absorbed
$O(\log(n/s))$ at fixed $s$ and large $n$.
These determinant factors are precisely the ones needed to
normalize the two Gaussian densities for $v_i$.

\paragraph{Unused scores.}
Let $\Delta_i$ be the difference between the realized active tie
and the old unit tie. Under $\mathcal T_w$,
\begin{equation}\label{e6:tie}
 \mathbb E[\Delta_i^2\mid\mathcal T_w]\le C s^2/H .
\end{equation}
In fact the mean score before conditioning changes by at most
$Cs/\sqrt H$, by the $e^\top M_i v_i$ slab, the bound on
$\|d_i\|$ and division by $\sqrt k$.
The noise of the active average has variance $s^2a_i^2/k$
before conditioning and no larger variance afterwards. Its
covariance with the same-side contrast vanishes. With the
opposite contrast its covariance, after normalizing both noises,
is a bounded multiple of $Pu_i$. Regression with $R^{-1}$
therefore shifts the mean by at most
$C\sum_j|u_{3-j}^\top b_j|/\sqrt k$. This proves \eqref{e6:tie}.

The vector of changes in unused mean scores is the restriction
of $M_i v_i+M_i d_i+(\mu_i-M_i)z_i'$. The last two terms have
combined squared norm at most $Cs^2 n/H$. By the unused slabs
each standardized argument $T_l$ is at least $-2-|h_l|$
on the $O(n/H)$ small slacks and at least
$1/(4\sqrt s)-|h_l|$ elsewhere, with
$\sum_l\mathbb E[h_l^2\mid\mathcal T_w]\le Cn/H$.
Here $h_l$ accounts for the last two terms and the common tie change.
The elementary bound $-\log\Phi(z)\le C(1+z_-^2)$ handles
the first group. In the second group, if $|h_l|\le1/(8\sqrt s)$
the cost is at most $C e^{-c/s}$, and otherwise it is at most
$C h_l^2$. Thus the total conditional expected negative log cost
is at most $Cn/H$.

Apply Jensen to the logarithm of the full product in
\eqref{e6:rice}. No independence between determinants and ties
is used. Translating from $w_i$ back to $v_i$ now bounds the
integral below by $e^{-Cn/H}\Pr\{\mathcal V\}$.
This proves Proposition~\ref{e6:survive}.
\end{proof}

\subsection{Transferring a count and taking a supremum}
\begin{proof}[Proof of Theorem~\ref{e6:main}]
Let $Q=q+N_n$, $q=e^{\gamma n}$ with fixed $\gamma>0$.
Choose $\delta$ so that small supports contribute at most
$e^{\gamma n/4}$. The updated count plus the same floor is $Q'$.
Sum the survival probabilities over the old large labels, counting
the floor as always preserved. The preserved mass is bounded
by $Q$ and has conditional mean at least $Q e^{-Cn\epsilon_s}/2$.
Thus with conditional probability at least $e^{-C'n\epsilon_s}$
on good inputs,
\begin{equation}\label{e6:count}
 \log Q'\ge\log Q-C'n\epsilon_s .
\end{equation}
Neither independence nor a second moment among labels is needed.
The constants are uniform over the prescribed correlation pair.

For deterministic $r,r'$ the updated game is an ordinary game
at $r'$. With probability at least $1/2$ the original game has
good geometry and $\log Q\ge\mathbb E\log Q-C_\gamma\sqrt n$.
Intersect with \eqref{e6:count} and apply the upper tail from
\eqref{ep6:entropybd} to $\log Q'$. This gives
\[
 \mathbb E\log Q-\mathbb E\log Q'
 \le C_\gamma(\sqrt n+n\epsilon_s+n\sqrt{\epsilon_s}).
\]
Reverse the parameters. On $K$, remove the floor at vanishing
normalized cost with the common small $\gamma$ from
Section~\ref{s6:sec}. This proves \eqref{e6:mod} with $h=s^4$.
On the full interval first take $\gamma$ arbitrarily small,
then $s$ small depending on $\gamma$. Each finite-size mean is
continuous on the closed interval by regularity at a fixed
parameter, the common-input coupling and bounded convergence.
This proves equicontinuity for the entire family.

For \eqref{e6:simul} fix $\gamma<b/8$.
If a regular parameter witnesses the strict event then a
rational one does by local constancy and continuity of $a_n$.
Choose the first such witness in a fixed enumeration. Take a
deterministic mesh with spacing at most $s^4$ and choose the
nearest mesh point $r'$ to that witness. By equicontinuity the
means differ by at most $b/8$ for small enough $s$. Apply
\eqref{e6:count} conditionally to the chosen pair on good inputs,
using the same fresh $U,V$ at every mesh point. With conditional
probability at least $e^{-C'n\epsilon_s}$ some updated mesh
logarithm divided by $n$ exceeds its own floored mean by $b/2$,
for all sufficiently large $n$. Each fixed mesh point has
unconditional probability at most $C e^{-c_{\gamma,b}n}$ of
this event. Choose $s$ small enough that $C'\epsilon_s<c_{\gamma,b}/2$.
Union over the fixed mesh and add the exponentially small
geometric exception. This proves \eqref{e6:simul} without
assuming that an adaptively selected updated game has the
ordinary law.

Finally the equicontinuous bounded means are uniformly Cauchy
whenever they converge on a dense interior set, by finite nets.
Convergence in probability and in every finite $L^p$ follows
at the endpoints as well. Almost sure convergence along every
prescribed sequence $r_n\to r$ under any coupling follows from
Theorem~\ref{ep6:concentration} and continuity of the limit.
\end{proof}

\begin{corollary}\label{e6:powers}
Extend $b_n(0,r)=a_n(r)$. For every finite $T>0$ the family
$b_n(\tau,r)$ is jointly equicontinuous on $[0,T]\times[-1,1]$.
\end{corollary}
\begin{proof}
For $\tau\in[\tau_*,T]$, $\tau_*>0$, repeat
Lemma~\ref{e6:geo} with failure probability at most
$e^{-(1+T\log4)n}$ for large $n$. This is possible by increasing
the norm constant and the constant in the count of small
coordinates and slacks, decreasing the overlap constant, and
then taking $s$ small. The net powers and the spectral bound
give any prescribed exponential rate in this order. Take
$\gamma<\log4$ and integrate \eqref{e6:count} to obtain
\[
 \mathbb E (Q')^\tau
 \ge e^{-C(1+T)n\epsilon_s}
       \left(\mathbb E Q^\tau-2^T e^{-n}\right).
\]
Removing the floor changes the normalized log moment by at most
$\gamma+(\log2)/n$. Reverse the comparison and let $\gamma$
be arbitrarily small. Variation in $\tau$ away from zero is
uniformly controlled since $\tau b_n(\tau,r)$ is
$\log4$-Lipschitz there by boundedness of $L_n$.
Theorem~\ref{ep6:exp} handles $\tau$ near zero, and the finitely
many small dimensions use continuity as before.
\end{proof}

No limit of the derivatives of a subsequential moment function
away from zero has been assumed. The corollary does not identify
the slope at zero from the value at power one.

\subsection{Application of pointwise growth estimates}
This application uses one additional input. For each fixed $r>-1$
suppose there are $d_r,e_r>0$ for which
\begin{equation}\label{eq:comp}
 \Pr\{d_r\le L_n(r)\le\beta(r)-e_r\}\longrightarrow1,\qquad
 b_n(1,r)\longrightarrow\beta(r).
\end{equation}
These are the pointwise growth and mean results of our companion
text: Theorem~1 (exponential growth and separation, for each fixed
$-1<r\le1$) and Theorem~6 (the exponent of the mean, for each fixed
$-1\le r\le1$) of its version~1.4 \cite{companion}. We state the
input separately to distinguish its role from the concentration,
exponential upper tail and equicontinuity proved above.

\begin{corollary}[A uniform gap from the mean count]\label{e6:gap}
Under \eqref{eq:comp}, on each compact $K\subset(-1,1]$ there is $a>0$ such that for
all large $n$,
\[
 \inf_{r\in K} a_n(r)\ge a,\qquad
 \Pr\left\{\exists r\in K\cap\mathcal U_n:
       N_n(r)\ge e^{-an}\mathbb E N_n(r)\right\}
      \le C e^{-c n}.
\]
Thus even a regular parameter selected after seeing both input
matrices obeys the upper separation, provided it lies in $K$.
The denominator at that parameter is the deterministic mean
function evaluated there.
\end{corollary}
\begin{proof}
By \eqref{eq:comp} and boundedness,
$\liminf_n a_n(r)>0$ and
$\liminf_n(b_n(1,r)-a_n(r))>0$ at each $r\in K$.
Joint equicontinuity and a finite cover of $K$ give one
positive lower bound $3a$ on both quantities for all large $n$.
On the indicated event some regular $r$ has
$L_n(r)-a_n(r)\ge2a$. Apply \eqref{e6:simul}. The event is
measurable in the completed law, for instance by exhausting each
open regularity condition by closed bounds on the finitely many
nonvanishing quantities and projecting over the compact parameter set.
\end{proof}

In particular \eqref{eq:comp} supplies \eqref{eq:lower} on each
compact $K\subset(-1,1]$. The bounds in \eqref{s6:tails} and
\eqref{e6:mod}, and \eqref{s6:bands} under the weighted versions
sketched in Section~\ref{s6:sec}, therefore apply up to identical
payoffs. At $r=1$ this gives $\operatorname{Var}L_n(1)\le C/n$
for the entire sequence. The qualitative concentration statement
at that endpoint follows directly from Theorem~\ref{main:conc}
even without \eqref{eq:comp}.
\section{What concentration determines}\label{sec:conclusions}

The sequence $a_n$ has a uniformly convergent subsequence along
every sequence of dimensions by boundedness and equicontinuity.
Every such limit is continuous, vanishes at $-1$, and governs the
log count along its subsequence. The possible dependence on the
subsequence is precisely the remaining question.

\begin{corollary}\label{cor:dense}
The following assertions are equivalent.
\begin{enumerate}
\item The means $a_n(r)$ converge at every member of some dense
subset of $(-1,1)$.
\item The means converge uniformly on $[-1,1]$ to a continuous
function $a$.
\item For each $r\in[-1,1]$ and each deterministic $r_n\to r$,
the variables $L_n(r_n)$ converge in probability to a deterministic
limit depending only on $r$.
\end{enumerate}
If they hold, the convergence in the third assertion is almost
sure under any coupling across dimensions.
\end{corollary}
\begin{proof}
By Theorem~\ref{main:continuity}, for each tolerance one can choose a
finite net from the dense set on which a Cauchy estimate implies a
uniform Cauchy estimate on the closed interval, with an arbitrarily
small increase in tolerance. This gives the second assertion.
Now $|a_n(r_n)-a(r)|\le\|a_n-a\|_\infty+|a(r_n)-a(r)|$.
Theorem~\ref{main:conc} proves the third assertion and its almost
sure version. Boundedness at each constant sequence gives the first.
\end{proof}

\paragraph{The size of the count.}
For each fixed $h>0$, with probability tending to one,
\[
 \exp(n(a_n(r)-h))\le N_n(r)\le\exp(n(a_n(r)+h))
\]
uniformly in the sense of Theorem~\ref{main:conc}. This statement
permits large multiplicative fluctuations. In particular it does
not imply $N_n/\mathbb E N_n\to1$. Under the growth input
\eqref{eq:comp}, Corollary~\ref{e6:gap} gives
$N_n(r)\le e^{-an}\mathbb E N_n(r)$ with probability at least
$1-Ce^{-cn}$, uniformly for $r$ in each compact subset $K$ of $(-1,1]$, with $a=a_K>0$. Establishing a unique
subsequential mean function would determine the exponential scale
of a typical count everywhere.

\subsection*{Finite checks}
The accompanying programs are finite tests of the algebra; they
prove nothing. The program \texttt{check\_projection.py} checks the
rank-one update on 60 rational examples, and \texttt{chart\_check.py}
checks 60 joint Gaussian regression identities and 12 Jacobian
identities for the fixed-sum coordinates. The third program,
\texttt{count\_examples.py}, enumerates all pairs of supports of
equal size in 40 four-action games with integer inputs.
For example, the same input pair (index 7, seed 69380453) gives
the counts below. Each column indexed by $k$ gives the number of equilibria
with exactly $k$ active actions on each side.
\begin{center}
\begin{tabular}{@{}r rrrr r@{}}
\toprule
$r$ & $k=1$ & $k=2$ & $k=3$ & $k=4$ & Total\\
\midrule
$-1$    & 0 & 0 & 1 & 0 & 1\\
$-9/20$ & 0 & 1 & 0 & 0 & 1\\
$0$     & 0 & 1 & 0 & 0 & 1\\
$1$     & 3 & 3 & 1 & 0 & 7\\
\bottomrule
\end{tabular}
\end{center}
At $r=-9/20$, positive rescaling of the column payoffs gives
$-9X+\sqrt{319}\,Y$, so signs can be checked exactly. The example
illustrates how both multiplicity and the support profile can
change. The integer inputs serve only to test the algebra. The
Gaussian tail bounds follow from the analytic arguments above.
\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable 5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved in the text without computer assistance, using no result of our other texts (standard published tools are cited where they are used):} Theorems~\ref{main:conc} and~\ref{main:continuity}; Lemma~\ref{ep:smallval} and Corollary~\ref{lem:intermediate}; Theorem~\ref{ep6:margin}, Lemma~\ref{lem:sep6} and Claims~\ref{mg:forward} and~\ref{mg:reverse}; Theorem~\ref{ep6:concentration}; Theorem~\ref{ep6:exp} and Corollary~\ref{ep6:tau}; the bounds \eqref{s6:tails}, \eqref{s6:change} and \eqref{s6:thin} and Proposition~\ref{s6:dim}; Theorem~\ref{e6:main}, Lemmas~\ref{e6:spectral}, \ref{e6:geo} and~\ref{d6:det}, Corollary~\ref{e6:logdet} (not used later), Proposition~\ref{e6:survive} and Corollary~\ref{e6:powers}; Corollary~\ref{cor:dense}. \emph{Proved given public statements of another text:} Corollary~\ref{e6:gap} and the remarks after it, given the input \eqref{eq:comp}, which is supplied by Theorems~1 and~6 of version~1.4 of our text \cite{companion} (both proved there without computer assistance; not yet peer reviewed). \emph{Sketch only:} the weighted versions of Theorems~\ref{ep6:margin}, \ref{ep6:concentration} and~\ref{ep6:exp} described in the paragraph on deterministic support weights in Section~\ref{s6:sec}; the bound \eqref{s6:bands} is proved given these weighted versions, and no other statement uses it. \emph{Tests only, not proofs:} the three programs of Section~\ref{sec:conclusions} (\texttt{check\_projection.py}, \texttt{chart\_check.py}, \texttt{count\_examples.py}) are finite tests of algebraic identities and of exact counts in small examples; they prove nothing.

\textbf{Limits:} The model has independent cells and standard Gaussian payoffs with a common within-cell correlation $r\in[-1,1]$. We do not prove that the means $a_n(r)$ converge; Corollary~\ref{cor:dense} reduces their convergence on $[-1,1]$ to convergence on a dense subset of $(-1,1)$. The simultaneous bound over correlations in Theorem~\ref{main:continuity} concerns upward deviations only and regular correlations only; no simultaneous lower bound is claimed. The exponent $\nu$ of the lower tail and the constants are not computed, and no claim of optimality is made. The modulus \eqref{e6:mod} and the quantitative bounds marked by $K$ are stated under the lower bound \eqref{eq:lower}, which this text does not prove; on compact subsets of $(-1,1]$ it follows from the companion text through \eqref{eq:comp}. The bound \eqref{s6:bands} rests on a sketch. The proofs have not been checked by a proof assistant.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{\repourl}, in the folders \texttt{code} and \texttt{results}; the file \texttt{README.md} there gives the command for each program and the environment. Section~\ref{sec:conclusions} describes what each program checks.\par}
\end{document}